\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{02f8dbea6e3fd3dd3ce4ef2bf687cc94ba4a66e4b434a70490a4b25af548c86d}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Fp}[1]{\mathbb F_{#1}}
\newcommand{\Zm}[1]{\mathbb Z/#1\mathbb Z}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\dual}[1]{#1^{*}}
\newcommand{\Perm}[1]{\mathfrak S_{#1}}
\newcommand{\res}[2]{#1|_{#2}}

\newcommand{\cir}[1]{\iota_{#1}}
\newcommand{\cd}[2]{\Delta^{#1}_{#2}}
\newcommand{\PR}[1]{\mathrm{PR}_{#1}}
\newcommand{\Sb}[2]{\mathcal S(#1,#2)}
\newcommand{\SbF}[2]{\mathcal S^{=}(#1,#2)}
\newcommand{\Rb}[2]{\mathcal R(#1,#2)}
\newcommand{\RbF}[2]{\mathcal R^{=}(#1,#2)}
\newcommand{\HS}[2]{\mathcal H(#1,#2)}
\newcommand{\Dec}[4]{\operatorname{Dec}_{#1}(#2,#3;#4)}
\newcommand{\topF}[1]{T_{#1}}
\newcommand{\SB}[3]{\mathcal B_{#1}(#2,#3)}
\newcommand{\pdiv}[2]{[#1]_{#2}}
\newcommand{\divp}[1]{#1^{\div}}

\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\symProd}{symProd}
\DeclareMathOperator{\bv}{bv}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\trdeg}{trdeg}

\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\flip}{flip}
\DeclareMathOperator{\hgt}{ht}

\title{Symmetric quintic forms and non-classical polynomial rank linear in partition rank}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Symmetric quintic forms and non-classical polynomial rank}

\hypersetup{
  pdftitle={Symmetric quintic forms and non-classical polynomial rank linear in partition rank},
  pdfauthor={Yifeng Li},
  pdfsubject={For every prime p and every D with 1 <= D <= 5, a non-classical polynomial of degree at most D on a finite-dimensional F_p-vector space is a function of O(R)+1 non-classical polynomials of degree at most D-1, where R bounds the partition rank of its top form, the multilinear form over F_p given by its D-th differences; one constant serves every p, D and dimension. A symmetric five-linear form of partition rank at most r on a finite-dimensional F_p-vector space agrees, on a subspace of codimension O(r), with a sum of symmetrised products of O(r) symmetric bilinear and trilinear forms, and if the form vanishes whenever p of its arguments are equal, the bilinear and trilinear forms can be chosen with the same property. Let D >= 1 and let c be a natural number. If, for every order e with 6 <= e <= D and every prime p, every symmetric e-linear form of partition rank at most r on a finite-dimensional F_p-vector space agrees, on the common kernel of m linear forms, with a linear combination of symmetrised products of M symmetric forms of orders between 2 and e-1, where m+M <= c(r+1), with generators that vanish whenever p of their arguments are equal if the form does, then for every prime p every non-classical polynomial of degree at most D on F_p^n is a function of O(R)+1 non-classical polynomials of degree at most D-1, with one constant for every p and n. The results are formalised in Lean 4.},
  pdfkeywords={partition rank, non-classical polynomials, symmetric multilinear forms, symmetrised products, finite fields, low characteristic, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For every prime $p$ and every $D$ with $1\le D\le5$, a non-classical polynomial of degree at most $D$ on a
finite-dimensional $\Fp p$-vector space is a function of $O(R)+1$ non-classical polynomials of
degree at most $D-1$, where $R$ bounds the partition rank of its top form, the multilinear form over
$\Fp p$ given by its $D$-th differences; one constant serves every $p$, $D$ and dimension. A symmetric
five-linear form of partition rank at most $r$ on a finite-dimensional $\Fp p$-vector space
agrees, on a subspace of codimension $O(r)$, with a sum of symmetrised products of $O(r)$
symmetric bilinear and trilinear forms, and if the form vanishes whenever $p$ of its arguments are
equal, the bilinear and trilinear forms can be chosen with the same property. Let $D\ge1$ and
$c\in\N$. If, for every order $e$ with $6\le e\le D$ and every prime $p$, every symmetric $e$-linear form of partition rank at most $r$ on a
finite-dimensional $\Fp p$-vector space agrees, on the common kernel of $m$ linear forms, with a
linear combination of symmetrised products of $M$ symmetric forms of orders between $2$ and $e-1$,
where $m+M\le c(r+1)$, with generators that vanish whenever $p$ of their arguments are equal if the
form does, then for every prime $p$ every non-classical polynomial of degree at most $D$ on $\Fp p^n$ is a function of
$O(R)+1$ non-classical polynomials of degree at most $D-1$, with one constant for every $p$ and $n$. The results are formalised in Lean~4.
\end{abstract}

\keywords{partition rank, non-classical polynomials, symmetric multilinear forms, symmetrised
products, finite fields, low characteristic, formal verification}

\section{Introduction}\label{sec:intro}

Let $p$ be a prime, $d\in\N$, $D=d+1$ and $P\colon\Fp p^n\to\T$ a non-classical polynomial of degree at
most $D$ (\cref{def:differences}). Its $D$-th differences do not depend on the base point and equal
$\cir p(\topF P(h))$ for a symmetric multilinear form $\topF P$ on $(\Fp p^n)^D$
(\cref{sec:defs-differences}). If this form has partition rank at most $R$ (\cref{def:split}), how many
non-classical polynomials of degree at most $d$ are needed to write $P$ as a function of them? Below the
characteristic the answer is linear in $R$: let $d,n,R\in\N$, let $p$ be a prime with $d+1<p$,
$X=\Fp p^n$, $P\colon X\to\T$ with $\deg P\le d+1$, and $T\colon X^{d+1}\to\Fp p$ a map of partition
rank at most $R$ with $\cd{d+1}hP(x)=\cir p(T(h))$ for all $h\in X^{d+1}$ and $x\in X$; then there are
$m\le2R+1$, maps $Q_i\colon X\to\T$ with $\deg Q_i\le d$ for $i\in\nset m$ and $F\colon\T^{\nset m}\to\T$
with $P(x)=F((Q_i(x))_i)$ for all $x\in X$.

\begin{proof}
As for top forms (\cref{sec:defs-differences}), $T$ is symmetric and multilinear, and its diagonal
$t(x)=T(x,\dots,x)$ has $\cd Dht(x)=\sum_{\sigma\in\Perm D}T(h\circ\sigma)=D!\,T(h)$. As $D<p$,
$c=(D!)^{-1}\in\Fp p$ exists, and $Q=P-\cir p\circ(ct)$ has vanishing $D$-th differences, so
$\deg Q\le d$. Write $T=\sum_{j<s}a_jb_j$ with $s\le R$ as in \cref{def:split}; the diagonals
$\alpha_j,\beta_j$ of $a_j,b_j$, composed with $\cir p$, have degree at most
$\card{A_j},\card{A_j^c}\le d$. As $P=Q+\cir p\circ\bigl(c\sum_j\alpha_j\beta_j\bigr)$ and $\cir p$ is
injective, $P$ is a function of the $2s+1\le2R+1$ inputs $Q$, $\cir p\circ\alpha_j$, $\cir p\circ\beta_j$.
\end{proof}

Corollary~1.10(a) of Li \cite[p.~5]{LiSymmetricV5} states this bound. For classical polynomials of degree
$D<p$ this diagonal evaluation, with one product per term, is the homogeneous case of the sketch of
proof of Theorem~4 of Mili\'cevi\'c \cite[p.~3]{MilicevicPartition}, and Janzer writes
$P=(D!)^{-1}T(x,\dots,x)+W$ with $\deg W\le D-1$ in deducing his Theorem~1.5 from Theorem~1.10
\cite[pp.~4--5]{JanzerPartition}. The primes $p\le D$, at which $D!=0$ in $\Fp p$, are the subject of
this paper; in degree five they are $2$, $3$ and $5$.

Li proved polynomial bounds in every characteristic \cite[Theorems~1.1 and~1.2, pp.~2--3, and
Corollaries~1.5 and~1.6, p.~4]{LiSymmetricV5}: for each order there are constants $C$ such that $P$
as above is a function of at most $C(1+R)^C$ polynomials of degree at most $d$, and that over every
field a symmetric $e$-linear form of partition rank at most $r$ agrees, on the common kernel of at most
$C(1+r)^C$ linear forms, with a linear combination of unnormalised symmetrised products of at most
$C(1+r)^C$ symmetric forms of orders between $2$ and $e-1$ (the results \texttt{R0117} and
\texttt{R0116} of batch \texttt{B0055} of \cite{clarelab2026math}). In order four he gives a linear bound for
the decomposition and, for odd $p$, the bound $3q\le31R+3$ on the number $q$ of inputs
\cite[Theorems~1.7 and~1.9, pp.~4--5]{LiSymmetricV5} (the results \texttt{R0141} and \texttt{R0142} of
batch \texttt{B0066}). He asks whether the bounds can be
taken to be $C(1+R)$ for every prime and $C(1+r)$ for every field \cite[Section~10, questions~(1)
and~(2), p.~75]{LiSymmetricV5}. For normalised polynomials Yang proves linear bounds in degree at
most three over $\Fp2$ and $\Fp3$ \cite[Theorems~6.2(i) and~6.3(ii), p.~23]{YangLowChar} and the bound
$23R/3+1$ in degree at most four over $\Fp2$, where he also bounds the number of atoms
\cite[Theorem~7.4, pp.~26--27]{YangLowChar}; he reduces a binary symmetric quartic with $l$ splits of
type $1|3$ and $m$ of type $2|2$ to $t$ alternating bilinear forms with $3t\le m$ on a subspace of
codimension at most $l+10m/3+t$ \cite[Proposition~7.2, p.~25]{YangLowChar}. Among the problems he
leaves open are linear-cost non-classical integration in degree four for $p=3$ and in degree five for
$p=2$, and explicit bounds of partition rank by analytic rank in order five without external black
boxes \cite[Section~9, item~(2), p.~32]{YangLowChar}.

\paragraph{Results.} The first theorem holds through degree five, with one constant for all primes.

\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
There is $C\in\N$ such that the following holds for every $d\in\N$ with $d\le4$. Let $p$ be a prime,
$n,R\in\N$, $X=\Fp p^n$, $P\colon X\to\T$ with $\deg P\le d+1$, and $T\colon X^{d+1}\to\Fp p$ a map of
partition rank at most $R$ with $\cd{d+1}hP(x)=\cir p(T(h))$ for all $h\in X^{d+1}$ and $x\in X$. Then
there are $m\le CR+1$, maps $Q_i\colon X\to\T$ with $\deg Q_i\le d$ for $i\in\nset m$ and
$F\colon\T^{\nset m}\to\T$ with $P(x)=F((Q_i(x))_i)$ for all $x\in X$. The same holds, for some
$C\in\N$, with $X$ an arbitrary finite-dimensional $\Fp p$-vector space; and, for some $C\in\N$, the conclusion
holds on such $X$ for every $P\colon X\to\T$ with $\deg P\le d+1$ whose top form $\topF P$ of order $d+1$ has
partition rank at most $R$.
\end{theorem}
\endgroup

The second assertion follows from the first through a linear isomorphism $\Fp p^n\to X$, since
differences commute with precomposition by linear maps and a split presentation pulls back to one of
the same length; the third is the second with $T=\topF P$ (\cref{sec:defs-differences}). For $d=0$ the
statement of \cref{thm:B} for $X=\Fp p^n$ holds with every $C\in\N$.

For $p=2$ and $d=4$, \cref{thm:B} gives the function-rank bound asked for in Yang's Section~9,
item~(2), for binary quintics (degree five, Yang's $d=5$). It answers question~(1) of Li for $d\le4$,
where his Theorem~1.9 covers $d=3$ for odd $p$. Its constant is existential: \cref{cor:slope} shows
that $C=12\,039\,116\,511\,247$ is admissible, and gives $3R+1$, $4R+1$ and $364R+1$ for $d=1,2,3$.
\Cref{thm:B} gives exact dependence on the inputs, not a correlation with a phase of lower degree.

Its proof rests on the following decomposition.

\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
Let $e\in\{2,3,4,5\}$, and let $f_e=1,1,4,20491$ for $e=2,3,4,5$. Let $p$ be a prime, $V$ a
finite-dimensional $\Fp p$-vector space, $r\in\N$ and $T\colon V^e\to\Fp p$ a symmetric multilinear
form of partition rank at most $r$. Then there are $m,M\in\N$ with $m+M\le f_er$, linear forms
$\ell_t\in\dual V$ for $t\in\nset m$, symmetric multilinear forms $S_i\colon V^{k_i}\to\Fp p$ with
$2\le k_i<e$ for $i\in\nset M$, all $p$-classical if $T$ is $p$-classical (\cref{def:symprod}), and
$c\colon\N^{\nset M}\to\Fp p$ such that
\[
T(h)=\sum_{\mu\in\nset{e+1}^{\nset M}}c(\mu)\symProd(S,\mu;h)
\]
for every $h\in V^e$ with $\ell_t(h_j)=0$ for all $j\in\nset e$ and $t\in\nset m$.
\end{theorem}
\endgroup

Tao and Ziegler \cite[Theorem~6.6, p.~24]{TaoZieglerLow} prove, assuming their inverse statement
$\mathrm{GIP}(s')$ for all $s'<s$, that a classical symmetric $(s+1)$-linear form of large bias on a
limit finite-dimensional space is, on a subspace of bounded index, a linear combination of boundedly
many products of symmetrised powers of classical symmetric forms of orders between $2$ and $s$.
At order four \cref{thm:A} comes from Li's Theorem~1.7 through its Lean proof in \texttt{B0066},
with further linear forms that make the generators classical in characteristic two
(\cref{lem:small}). At order five \cref{thm:A} answers question~(2) of Li over finite prime fields in
finite dimension. The third theorem passes from such decompositions to integration at every degree.

\begingroup\lettered{C}
\begin{theorem}\label{thm:C}
Let $d,c\in\N$, and suppose that for every $e\in\N$ with $6\le e\le d+1$ the assertion of \cref{thm:A}
holds at order $e$ with $m+M\le c(r+1)$ in place of $m+M\le f_er$. Then there is $C\in\N$ such that the
statement of \cref{thm:B} for $X=\Fp p^n$ holds for this $d$ and this $C$. Moreover, if $\kappa\colon\N\to\N$ and for
every $e\in\N$ with $6\le e\le d+1$ the assertion of \cref{thm:A} holds at order $e$ with
$m+M\le\kappa(e)(r+1)$, then there is $C\in\N$ such that the statement of \cref{thm:B} for $X=\Fp p^n$ holds
with this $C$ for every $j\in\N$ with $j\le d$ in place of $d$.
\end{theorem}
\endgroup

Thus a positive answer to question~(2) of Li at the orders $6,\dots,d+1$, on finite-dimensional spaces
over prime fields, gives a positive answer to question~(1) at $d$.

Arisan \cite[Lemma~5, p.~3; Lemmas~9 and~10, pp.~17--18; Proposition~11, p.~19]{ArisanU5U6} proves a
reduction of the maximal rank of a linear space of matrices, a change of field for the slope, a
polar-slope criterion for regularity and free coordinates on five slots. In this paper the
corresponding steps are the compression of \cref{lem:compression}(b), used in the regularisation with
the cost of \cref{prop:regularise}, the change of field with the factor $8$
of \cref{prop:descent}, the dimension estimate of \cref{prop:quadrics}, proved by induction over
generic points, and, from the resulting coordinates, the symmetric generators of
\cref{lem:lift,prop:cost}.

\paragraph{The proofs.} At order five a split of type $1|4$ costs one linear form, and a split of type
$2|3$ leaves a bilinear form times a trilinear form; for $u$ splits of the first kind and $v$ of the
second, the bilinear factors and their transposes span a space $B$ of dimension at most $2v$
(\cref{sec:pencils}). The space $B$ has \emph{slope} $>L$ if every nonzero subspace $Z\le B$ contains a
form of rank greater than $L\dim Z$. A violating subspace is removed by a restriction of codimension at
most $8L\dim Z$ that lowers $\dim B$ by at least $\dim Z$ (\cref{prop:regularise}), so slope $>1280$
costs at most $8\cdot1280\cdot2v=20480v$ linear forms, and over the algebraic closure the slope is then
$>160$ (\cref{prop:descent}). For a basis $(\beta_i)_{i<b}$ of the restricted space, the $10b$ quadrics
$\beta_i(X_a,X_c)$, $a<c$, in five copies of the space have a polar pencil of slope $>16$
(\cref{lem:polar}), an induction on compressed pencils bounds the dimension of their common zero set
(\cref{lem:trdeg,prop:quadrics}), and they form a regular sequence (\cref{lem:regular}). Their first
relations (\cref{prop:firstrel}) make the coefficients of the fifteen matchings of five slots into two
pairs and a singleton unique (\cref{prop:matchings}). Averaging over a stabiliser of order two when
$2\ne0$ and over three cosets when $3\ne0$, after a transposition correction supplied by one matching
coefficient in characteristic two, gives symmetric representatives (\cref{lem:lift}), and $3b$ further
linear forms with $2b$ generators complete the decomposition (\cref{prop:cost}). With $b\le2v$ the
total is $u+20480v+10v=u+20490v\le20491r$ for a presentation of length $r$; charging the restriction
only for the dimension it removes lowers this to $20480r$ (\cref{cor:splitcost,cor:slope}).

\Cref{thm:C} is proved at every order with two budgets, the linear forms cut and the integer inputs.
On the common kernel, classical generators are lifted to integer functions whose binomial coefficients
integrate all symmetrised products with one shared list of inputs
(\cref{prop:inputs,prop:topdiff,prop:classical}). For $p\le D$ and a projection $\pi$ onto the kernel,
the polynomial $p\,(P\circ\pi)$ has degree at most $D-p+1$, and its difference of that order is
obtained from the original top difference by repeating one direction $p$ times and changing the sign
(\cref{prop:contraction,prop:twobudgets}); it is integrated by induction, divided by $p$ and
subtracted. The two budgets satisfy a linear recurrence (\cref{lem:linearbudgets}), and translation
along the cut directions recovers $P$ on the whole space
(\cref{prop:telescoping}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0169}{\texttt{B0169}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:A} and the first assertions of \cref{thm:B,thm:C}
are the results \texttt{R0424}, \texttt{R0425} and \texttt{R0426}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0055/lean}{\texttt{papers/P0055/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Splits, labelled partitions and differences}\label{sec:defs}

This section defines the objects of \cref{thm:A,thm:B,thm:C}. Parameters lie in $\N\ni0$;
$\nset a=\{0,\dots,a-1\}$, $a\tm b=\max(a-b,0)$. $V^k$ is the set of maps
$h\colon\nset k\to V$, $(h\circ\sigma)_j=h_{\sigma(j)}$ for $\sigma\in\Perm k$, and $\res hB$ is the
restriction to $B\subseteq\nset k$; $T$ on $V^k$ is \emph{symmetric} if $T(h\circ\sigma)=T(h)$ always.
$\Zm p$ is $\Z$ modulo $p\in\N$, written $\Fp p$ for prime $p$; $\dual V$ is the dual space, $\T=\R/\Z$,
and quantified vector spaces are sets of one fixed universe.

\subsection{Forms and splits}\label{sec:defs-splits}

\begin{definition}\label{def:split}
Let $K$ be a commutative ring, $V$ a $K$-module and $T\colon V^e\to K$ a map. A \emph{split
presentation of length $s$}, $\PR s(T)$, consists of sets $A_j\subseteq\nset e$, $j<s$, with $A_j$ and
$A_j^c=\nset e\setminus A_j$ nonempty, and multilinear $a_j\colon V^{A_j}\to K$,
$b_j\colon V^{A_j^c}\to K$, with
\[
T(h)=\sum_{j<s}a_j(\res h{A_j})\,b_j(\res h{A_j^c})\qquad\text{for all }h\in V^e.
\]
\end{definition}

$T$ has \emph{partition rank at most} $r$ if $\PR s(T)$ holds for some $s\le r$.

\begin{definition}\label{def:decomp}
Let $K$ be a field and $V$ a $K$-vector space.
\begin{enumerate}[label=(\alph*)]
\item $f\colon V^e\to K$ is \emph{multilinear on} $B\subseteq\nset e$ if $f(h)$ depends only on
$\res hB$ and is additive and $K$-homogeneous in each $h_i$, $i\in B$.
\item A finite set $\mathcal P$ of nonempty, pairwise disjoint subsets of $\nset e$ with union $J$ is a
\emph{partition} of $J$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:symprod}
Let $K$ be a commutative ring and $V$ a $K$-module.
\begin{enumerate}[label=(\alph*)]
\item For multilinear $S\colon V^k\to K$, $B\subseteq\nset e$ and $h\in V^e$, $\bv(S,B;h)=
S(h_{b_0},\dots,h_{b_{k-1}})$ if $B=\{b_0<\dots<b_{k-1}\}$, and $\bv(S,B;h)=0$ if $\card B\ne k$.
\item Let $M\in\N$, $k\colon\nset M\to\N$, and let $S=(S_i)_{i\in\nset M}$ be multilinear forms
$S_i\colon V^{k_i}\to K$. For $\mu\colon\nset M\to\N$ and $h\in V^e$,
\[
\symProd(S,\mu;h)=\sum_{\mathcal P}\ \sum_{l}\ \prod_{B\in\mathcal P}\bv(S_{l(B)},B;h),
\]
where $\mathcal P$ runs over the partitions of $\nset e$ and $l$ over the maps
$l\colon\mathcal P\to\nset M$ with $\card{l^{-1}(i)}=\mu_i$ for every $i\in\nset M$.
\item Multilinear $T\colon V^e\to K$ is \emph{$p$-classical}, $p\in\N$, if $T(h)=0$ whenever
$h_i=h_j$ for all $i,j$ in some $A\subseteq\nset e$ with $\card A=p$.
\end{enumerate}
\end{definition}

No factorial enters $\symProd$, and a repeated label counts each partition once: for $e=4$, $M=1$,
$k_0=2$ and $\mu_0=2$ there is one term for each pairing of $\nset4$,
\[
\symProd(S,(2);h)=S_0(h_0,h_1)S_0(h_2,h_3)+S_0(h_0,h_2)S_0(h_1,h_3)+S_0(h_0,h_3)S_0(h_1,h_2).
\]

\subsection{Differences and the two predicates}\label{sec:defs-differences}

\begin{definition}\label{def:differences}
\begin{enumerate}[label=(\alph*)]
\item For $a\in\Zm p$, $\val(a)\in\N$ is its least representative ($\card a$ if $p=0$), and
$\cir p(a)=\val(a)/p\bmod1\in\T$, with $\val(a)/0=0$.
\item For additive commutative groups $V,G$, $P\colon V\to G$, $h\in V^k$ and $x\in V$,
\[
\cd kh P(x)=\sum_{I\subseteq\nset k}(-1)^{k-\card I}\,P\Bigl(x+\sum_{i\in I}h_i\Bigr).
\]
$P$ has \emph{degree at most $D$}, $\deg P\le D$, if $\cd{D+1}hP(x)=0$ for all $h\in V^{D+1}$ and
$x\in V$. A \emph{non-classical polynomial} on $V$ is a map $P\colon V\to\T$ of degree at most $D$ for
some $D\in\N$.
\item For $P\colon V\to\T$ the \emph{top form} $\topF P\colon V^k\to\Zm p$ of order $k$ sends $h$ to an
element $a$ with $\cir p(a)=\cd khP(0)$, fixed by a choice function, if one exists, and to a fixed
element otherwise.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:bounds}
Let $e,d\in\N$ and $f\colon\N\to\N$.
\begin{enumerate}[label=(\alph*)]
\item $\Sb ef$: for every prime $p$, finite-dimensional $\Fp p$-vector space $V$, symmetric
multilinear $T\colon V^e\to\Fp p$ and $r\in\N$ such that $T$ has partition rank at most $r$, there are
$m,M\in\N$, $\ell\colon\nset m\to\dual V$, $k\colon\nset M\to\N$, multilinear
$S_i\colon V^{k_i}\to\Fp p$ for $i\in\nset M$ and $c\colon\N^{\nset M}\to\Fp p$ with
\begin{enumerate}[label=(\roman*)]
\item $m+M\le f(r)$;
\item $2\le k_i<e$ and $S_i$ is symmetric for every $i$;
\item if $T$ is $p$-classical, then so is every $S_i$;
\item for every $h\in V^e$ with $\ell_t(h_j)=0$ for all $j$ and $t$,
\[
T(h)=\sum_{\mu\in\nset{e+1}^{\nset M}}c(\mu)\symProd(S,\mu;h).
\]
\end{enumerate}
\item $\Rb df$: for all $p,n,R\in\N$, with $X=(\Zm p)^n$, and all maps $P\colon X\to\T$ and
$T\colon X^{d+1}\to\Zm p$ such that $p$ is prime, $\deg P\le d+1$, $T$ has partition rank at most $R$
and
\[
\cd{d+1}hP(x)=\cir p(T(h))\qquad\text{for all }h\in X^{d+1}\text{ and }x\in X,
\]
there are $m\in\N$, $Q_i\colon X\to\T$ for $i\in\nset m$ and an arbitrary map $F\colon\T^{\nset m}\to\T$ with
$m\le f(R)$, $\deg Q_i\le d$ for every $i$, and $P(x)=F\bigl((Q_i(x))_i\bigr)$ for every $x$.
\item The \emph{fixed-length} statements $\SbF ef$ and $\RbF df$ replace the partition rank hypothesis
in (a) and (b) by $\PR r(T)$ and $\PR R(T)$.
\item For prime $p$, an $\Fp p$-vector space $V$, multilinear $T\colon V^e\to\Fp p$ and $N\in\N$,
$\HS TN$ means that there are $m,M,\ell,k,S,c$ as in (a) with (ii)--(iv) and $m+M\le N$.
\end{enumerate}
\end{definition}

\paragraph{Top forms.} Let $p$ be prime, $V$ an $\Fp p$-vector space, $D\ge1$ and $P\colon V\to\T$ with
$\deg P\le D$. Then $\cd DhP(x)=\cir p(\topF P(h))$ for all $h\in V^D$ and $x\in V$, the top form $\topF P$
of order $D$ is symmetric and multilinear on $\nset D$, and it is the only map $T\colon V^D\to\Fp p$ with
$\cd DhP(x)=\cir p(T(h))$ for all $h$ and $x$. Indeed, as $\deg P\le D$, the difference is independent of
$x$, symmetric in $h$ and additive in each direction, and consequently takes values in the subgroup $\T[p]=\{t\in\T:pt=0\}$. Transport
through the additive isomorphism $\cir p\colon\Fp p\to\T[p]$ makes it additive, hence $\Fp p$-linear, in
each direction, and injectivity of $\cir p$ gives the identity, the symmetry and the uniqueness.

\paragraph{Monotonicity and projections.} Let $e,d\in\N$ and $f,g\colon\N\to\N$. If $f$ is
nondecreasing, $\SbF ef$ implies $\Sb ef$ and $\RbF df$ implies $\Rb df$: apply the fixed-length
statement at the given length $s\le r$, and $f(s)\le f(r)$. Taking $s=r$, $\Sb ef$ implies $\SbF ef$
for every $f$. If $f\le g$ pointwise, then
$\SbF ef$ implies $\SbF eg$ and $\RbF df$ implies $\RbF dg$ with the same witnesses. Now let $p$ be prime,
$V$ an $\Fp p$-vector space and $T\colon V^e\to\Fp p$ multilinear. If $\HS TN$ and $N\le N'$, then
$\HS T{N'}$. If $V$ is finite-dimensional, $U\le V$, $\dim V\le\dim U+c$ and $\HS{\res T{U^e}}N$, then
$\HS T{c+N}$: pull everything back along a projection $\pi\colon V\to U$ fixing $U$ and append at most $c$
linear forms with common kernel $U$; $\bv$, $\symProd$ and $p$-classicality commute with the
substitution, and restriction preserves $p$-classicality. This applies to $U=\bigcap_{t<c}\ker\psi_t$
for $\psi_0,\dots,\psi_{c-1}\in\dual V$, as $\dim V\le\dim U+c$ by rank and nullity for
$v\mapsto(\psi_t(v))_{t<c}$.

\section{Restricting the bilinear factors}\label{sec:pencils}

For vector spaces $X,Y$ over a field $K$, a bilinear form $\beta\colon X\times Y\to K$ has \emph{rank}
$\rk\beta=\dim\{\beta(x,\cdot):x\in X\}$, the dimension of its image in $\dual Y$; for $X=Y$ its
\emph{flip} is $\beta^{\flip}(x,y)=\beta(y,x)$, and a space $B$ of bilinear forms on $X$ is
\emph{flip-stable} if $\beta^{\flip}\in B$ for all $\beta\in B$. For a linear map $f\colon U\to X$ we
write $B\circ f=\{\beta(f(\cdot),f(\cdot)):\beta\in B\}$, and $\res BU=B\circ\iota$ for a subspace $U\le X$
with inclusion $\iota$.

\subsection{Orders up to four}\label{sec:pencils-small}

\begin{lemma}\label{lem:small}
\begin{enumerate}[label=(\alph*)]
\item For every $e\le3$, $\SbF e{r\mapsto r}$ holds.
\item $\SbF4{r\mapsto4r}$ holds.
\item For every $e\le4$, $\SbF e{r\mapsto4r}$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $T=\sum_{j<r}a_jb_j$ (\cref{def:split}). (a) As $e\le3$, $A_j$ or $A_j^c$ is a singleton $\{i_j\}$,
with factor $\psi_j(h_{i_j})$, $\psi_j\in\dual V$. Take $m=r$, $\ell=\psi$, $M=0$ and $c=0$: on the common
kernel every term vanishes, and the right-hand side of \cref{def:bounds}(a)(iv) vanishes because its
coefficient function is identically zero.

(b) Let $u$ and $v$ count the $j$ with $\card{A_j}\ne2$ and $\card{A_j}=2$. Li's order-four decomposition
\cite[Theorem~1.7]{LiSymmetricV5}, through its Lean proof \texttt{R0141} in batch \texttt{B0066} of \cite{clarelab2026math}, gives $k,t\in\N$,
$\ell\colon\nset k\to\dual V$, symmetric bilinear $B_i$ ($i<t$) and a symmetric matrix $C$ with
$3k\le3u+10v$, $3t\le v$ and $T(h)=\sum_{i,j<t}C_{ij}\sum_{a=1}^{3}B_i(h_0,h_a)B_j(h_b,h_c)$ on the common
kernel of $\ell$, where $\{b<c\}=\nset4\setminus\{0,a\}$. Append the $t$ cuts $\delta_i(x)=B_i(x,x)$ if
$p=2$ (linear, as $2=0$ and $z^2=z$ in $\Fp2$) and $\delta_i=0$ otherwise. With $U$ the common kernel of
all $k+t$ cuts and $\pi\colon V\to U$ a projection fixing $U$, the forms $S_i=B_i(\pi\cdot,\pi\cdot)$ are
symmetric of order $2$, $p$-classical (on two slots $p$ equal arguments force $p=2$, and then $S_i(y,y)=\delta_i(\pi y)=0$ as $\pi y\in U$) and equal to $B_i$ on
$U$. Give the partition $\{0,a\},\{b,c\}$ labelled $i,j$ the coefficient $C_{ij}$ and all other labelled
partitions $0$; by symmetry of $C$ this coefficient is invariant under permutations of positions, and
correctly sized labelled partitions with equal label counts differ by a permutation, so it is constant on
each class, whose sum is $\symProd$. This gives $c$ and $\HS T{k+2t}$ with $k+2t\le u+4v\le4r$.

(c) Combine (a), (b) and enlarging the bound (\cref{sec:defs-differences}).
\end{proof}

\subsection{Order five: pairs and triples}\label{sec:pencils-five}

The proof of \cref{thm:A} at $e=5$ begins here and is resumed in \cref{sec:lifts-proofA}. Let $p$ be
prime, $V$ a finite-dimensional $\Fp p$-vector space and $T\colon V^5\to\Fp p$ a map with $\PR r(T)$,
$T=\sum_{j<r}a_jb_j$ as in \cref{def:split}. Let $u$ be the number of $j$ with $A_j$ or $A_j^c$ a
singleton and $v=r-u$ the number of the others, in which one side is a pair. Index the first kind by
$t<u$: if the singleton is $\{i\}$, as in $a_j(h_2)b_j(h_0,h_1,h_3,h_4)$, its factor is $\psi_t(h_i)$ with
$\psi_t\in\dual V$, and the term vanishes when $\psi_t(h_i)=0$. Index the second kind by $t<v$, as in
$a_j(h_1,h_3)b_j(h_0,h_2,h_4)$, exchanging the factors if $A_j$ has three elements. Writing the pair as
$J_t=\{j_0<j_1\}$ and its complement as $c_0<c_1<c_2$, the factor on the pair is
$F_t(h_{j_0},h_{j_1})$ for a bilinear form $F_t$, by additivity and homogeneity of the factor on the
two-element side in each slot, and the other factor is $G_t(h_{c_0},h_{c_1},h_{c_2})$ for a trilinear
form $G_t$, after reindexing its slots. Then
\[
T(h)=\sum_{t<v}F_t(h_{j_0(t)},h_{j_1(t)})\,G_t(h_{c_0(t)},h_{c_1(t)},h_{c_2(t)})
\]
for all $h$ with all $h_i$ in the common kernel $W_0$ of the $u$ forms $\psi_t$. On $W_0$ the space $B_0$
spanned by the restrictions of $F_t$ and $F_t^{\flip}$, $t<v$, is flip-stable, since flipping is linear
and exchanges the two lists, and $\dim B_0\le2v$. In \cref{sec:lifts-proofA}, \cref{prop:regularise} is
applied to $B_0$ with $L=1280$ and $E_3=\Fp{p^3}$.

\subsection{Specialising a pencil}\label{sec:pencils-specialise}

Let $E$ be a field, $\mathsf m,\mathsf n$ finite sets, $k\in\N$ and $D_0,\dots,D_{k-1}\in E^{\mathsf m\times\mathsf n}$.
For a field extension $E'$ of $E$ and $a\in E'^k$ put $A(a)=\sum_{l<k}a_lD_l$, and let
$A(z)=\sum_lz_lD_l$ over the polynomial ring $E[z_0,\dots,z_{k-1}]$. The \emph{generic rank} $g$ is the
largest $t$ such that some $t\times t$ minor of $A(z)$ is a nonzero polynomial; $t=0$ qualifies, and
$t\le\card{\mathsf m}$.

\begin{lemma}\label{lem:specialise}
In this setting, let $E'$ be a field extension of $E$.
\begin{enumerate}[label=(\alph*)]
\item $\rk A(a)\le g$ for every $a\in E'^k$.
\item If $x\in E'^k$ and $f\mapsto f(x)$ is injective on $E[z_0,\dots,z_{k-1}]$, then $g\le\rk A(x)$.
\item If $E'$ is finite with $q$ elements, then $q\,(g\tm\rk A(a))\le g$ for some $a\in E'^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
The rank of a matrix over a field is the largest size of a nonzero minor, and minors commute with
substitution and with field embeddings; this gives (a) and (b). For (c) let $\delta$ be a nonzero
$g\times g$ minor of $A(z)$, of degree at most $g$ and still nonzero over $E'$: at $b\in E'^k$ a
transvection normal form of the submatrix shows that every monomial of $\delta(b+z)$ has degree at least
$g\tm\rk A(b)$, while the least degrees $\mu_b(\delta)$ of these monomials satisfy
$q\sum_{b\in E'^k}\mu_b(\delta)\le g\,q^k$ by induction on $k$, so some $a$ has
$q\,(g\tm\rk A(a))\le q\,\mu_a(\delta)\le g$.
\end{proof}

\subsection{Compression}\label{sec:pencils-compression}

The next lemma removes a space of bilinear forms of rank at most $v$ at the price of $4v$ linear
conditions on each side. Part (a) is used again in \cref{sec:descent}.

\begin{lemma}\label{lem:compression}
\begin{enumerate}[label=(\alph*)]
\item Let $F$ be a field, $\tau$ an indeterminate, $\mathsf m,\mathsf n,\mathsf d_1,\mathsf d_2$ finite sets,
$L,M\in F^{\mathsf m\times\mathsf n}$, $P_1\in F^{\mathsf m\times\mathsf d_1}$ and $P_2\in F^{\mathsf n\times\mathsf d_2}$ with
$P_1^{\top}L=0$ and $LP_2=0$. Then $\rk L+\rk(P_1^{\top}MP_2)\le\rk(\tau L+M)$, the last rank taken over $F(\tau)$.
\item Let $E$ be a finite field, $E_3$ an extension field of $E$ of degree $3$, $v\in\N$, $X,Y$
finite-dimensional $E$-vector spaces and $D$ a subspace of the bilinear forms $X\times Y\to E$ with
$\rk\beta\le v$ for all $\beta\in D$. Then there are subspaces $X'\le X$ and $Y'\le Y$ with
$\dim X\le\dim X'+4v$, $\dim Y\le\dim Y'+4v$ and $\beta(x,y)=0$ for all $\beta\in D$, $x\in X'$, $y\in Y'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Bordering a nonsingular submatrix $N_s$ of $P_1^{\top}MP_2$ by a nonsingular submatrix $L_s$ of $L$
gives a square matrix $Q_1^{\top}(\tau L+M)Q_2$, with $Q_1,Q_2$ made of columns of $P_1,P_2$ and
coordinate vectors, of size $\rk L+\rk(P_1^{\top}MP_2)$; as $P_1^{\top}L=0=LP_2$, its determinant is, by
the Schur complement, $\det N_s\det L_s$ times a polynomial monic in $\tau$, so it is nonsingular.
(b) For the matrices $D_l$ of a spanning family of $D$, \cref{lem:specialise}(c) over $E$ and over $E_3$
gives generic rank $g\le2v$ and $a\in E_3^k$ with $8(g\tm\rk A(a))\le g$. The common left and right
kernels of the three $E$-components of $A(a)$ cost at most $3v$ on each side, and by (a) and
\cref{lem:specialise}(a),(b) the compressed pencil has all values of rank at most $\fl{v/4}$. Strong
induction on $v$ then gives a total loss of $3v+4\fl{v/4}\le4v$ on each side.
\end{proof}

\subsection{Regularisation}\label{sec:pencils-regularise}

Let $K$ be a field, $W$ a finite-dimensional $K$-vector space, $B$ a space of bilinear forms on $W$ and $L\in\N$. We say that
$B$ has \emph{slope} $>L$ if every nonzero subspace $D\le B$ contains some $\beta$ with
$\rk\beta>L\dim D$. A violating $D$ of dimension $a$ costs $8La$ conditions and lowers the dimension of
the restricted space by at least $a$, so the total cost is linear.

\begin{proposition}\label{prop:regularise}
\begin{enumerate}[label=(\alph*)]
\item Let $E$ be a finite field, $E_3$ an extension field of $E$ of degree $3$, $W$ a finite-dimensional
$E$-vector space, $B_0$ a subspace of the bilinear forms on $W$ and $L\in\N$. Then there is a subspace
$U\le W$ with $\dim\res{B_0}U\le\dim B_0$ and $\dim W\le\dim U+8L(\dim B_0-\dim\res{B_0}U)$ such that
$\res{B_0}U$ has slope $>L$.
\item Let $K$ be a field, $U$ and $W$ $K$-vector spaces in arbitrary universes, $f\colon U\to W$ linear and $B$ a flip-stable space of
bilinear forms on $W$. Then $B\circ f$ is flip-stable.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We show that for every subspace $U\le W$ there is $U'\le U$ with
$\dim\res{B_0}{U'}\le\dim\res{B_0}U$ and $\dim U+8L\dim\res{B_0}{U'}\le\dim U'+8L\dim\res{B_0}U$ such
that $\res{B_0}{U'}$ has slope $>L$, by strong induction on
$\dim\res{B_0}U$. If $\res{B_0}U$ has slope $>L$, take $U'=U$. Otherwise there is a nonzero
$D\le\res{B_0}U$, of dimension $a>0$, with $\rk\beta\le La$ for all $\beta\in D$. \Cref{lem:compression}(b)
on $X=Y=U$ with $v=La$ gives $X',Y'\le U$ of codimension at most $4La$ on which $D$ vanishes, and
$U_1=X'\cap Y'$ satisfies $\dim U_1\ge\dim X'+\dim Y'-\dim U\ge\dim U-8La$. Restriction from $U$ to $U_1$ is a
linear map $\rho$ on $\res{B_0}U$ with $\rho(\res{B_0}U)=\res{B_0}{U_1}$, as restrictions compose, and with
$D\le\ker\rho$, as every $\beta\in D$ vanishes on $X'\times Y'\supseteq U_1\times U_1$. By rank and nullity
$\dim\res{B_0}{U_1}+a\le\dim\res{B_0}U$, so the induction hypothesis applies to $U_1$ and gives
$U'\le U_1$ with $\dim\res{B_0}{U'}\le\dim\res{B_0}{U_1}$ and
$\dim U_1+8L\dim\res{B_0}{U'}\le\dim U'+8L\dim\res{B_0}{U_1}$. Adding,
\[
\dim U+8L\dim\res{B_0}{U'}\le\dim U'+8L\bigl(\dim\res{B_0}{U_1}+a\bigr)\le\dim U'+8L\dim\res{B_0}U .
\]
Take $U=W$; then $\dim\res{B_0}W\le\dim B_0$, as $\res{B_0}W$ is the image of $B_0$ under a linear map,
and the two inequalities give the assertion.

(b) $\beta(f(y),f(x))=\beta^{\flip}(f(x),f(y))$ with $\beta^{\flip}\in B$.
\end{proof}

\section{The rank condition over the algebraic closure}\label{sec:descent}

\Cref{prop:regularise} leaves a space of bilinear forms over $\Fp p$ of slope $>1280$, while the
dimension estimate of \cref{sec:quadrics} is made over an algebraic closure. The rank condition survives
the extension of scalars at the price of a factor $8$; part (ii) below is the form used there.
Throughout, $p$ is a prime and $\overline{\Fp p}$ an algebraic closure of $\Fp p$. For square matrices
$A_0,\dots,A_{k-1}$ of size $n$ over $\Fp p$, a field $K\supseteq\Fp p$ and $c\in K^k$ we put
$A(c)=\sum_{l<k}c_lA_l$; vectors are columns. Slope and rank are as defined before \cref{prop:regularise}.

\begin{proposition}\label{prop:descent}
Let $p$ be a prime.
\begin{enumerate}[label=(\roman*)]
\item Let $k,n,C\in\N$ with $C\ge1$ and let $A_0,\dots,A_{k-1}$ be square matrices of size $n$ over
$\Fp p$. Suppose that every nonzero subspace $D\le\Fp p^k$ contains some $c$ with
$8C\dim D<\rk A(c)$. Then every nonzero $\overline{\Fp p}$-subspace $D\le\overline{\Fp p}^{\,k}$
contains some $c$ with $C\dim D<\rk A(c)$.
\item Let $W$ be a finite-dimensional $\Fp p$-vector space and $B$ a subspace of the space of
bilinear forms $W\times W\to\Fp p$ with slope $>1280$. Then the $\overline{\Fp p}$-span of the base
changes $\gamma_{\overline{\Fp p}}$ (bilinear forms on $\overline{\Fp p}\otimes W$) of the forms
$\gamma\in B$ has slope $>160$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textit{Step 1: a feasible weighting.} Suppose that (i) fails for some $D\le K^k$, $K=\overline{\Fp p}$, of
dimension $t\ge1$, so that $\rk A(c)\le Ct$ for $c\in D$. Choose $c_0\in D$ with $j=\rk A(c_0)$ largest and
put $L=A(c_0)$. For $c\in D$ and $z\in K$, $zL+A(c)=A(zc_0+c)$ with $zc_0+c\in D$ has rank at most $j$ by the choice
of $c_0$; hence so has $\tau L+A(c)$ over $K(\tau)$, as a nonzero minor of size $j+1$ would not vanish at
some $z$ of the infinite field $K$. For $u^{\mathsf T}L=0$
and $Lw=0$, \cref{lem:compression}(a) with $P_1=u$, $P_2=w$ and $M=A(c)$ gives
$\rk L+\rk(u^{\mathsf T}A(c)w)\le\rk(\tau L+A(c))\le\rk L$, so every $A(c)$,
$c\in D$, vanishes between the left and right kernels $L'$, $R$ of $L$, of dimension $n-j$.

For a field $E\supseteq\Fp p$ a \emph{weighted triple} $\Phi=(e,x;r,y;q,z)$ consists of bases $e$ of $E^k$
and $r,q$ of $E^n$ and real weights $x\in\R^k$, $y,z\in\R^n$; it is \emph{feasible} if all weights are
nonnegative and
\begin{equation*}\tag{$\ast$}
x_i+y_a+z_b<1\ \Longrightarrow\ r_a^{\mathsf T}A(e_i)q_b=0\quad\text{for all }i,a,b,
\qquad
\sum_ix_i+\frac{\sum_ay_a+\sum_bz_b}{4C}\le k-\frac12 .
\end{equation*}
Extending bases of $D$, $L'$ and $R$ to bases of $K^k$, $K^n$, $K^n$, with weight $0$ inside and $1$ on the
added vectors, gives a feasible triple over $K$: a sum of weights below $1$ has all three weights $0$,
and the cost is at most $k-t+2Ct/(4C)\le k-\frac12$.

\textit{Step 2: a finite field.} The entries of these bases generate a finite subfield $E\le K$; vectors of
$E^m$ independent over $K$ are independent over $E$, and $r^{\mathsf T}A(c)q$ is computed in $E$, so the
same data form a feasible triple over $E$. The map $\sigma(a)=a^p$ is an automorphism of $E$ whose fixed
points, roots of $X^p-X$, are the elements of $\Fp p$.

\textit{Step 3: invariant flags.} For a basis $f$ of $E^m$, weights $x$ and $s\in\R$ let $\Lambda_s(f,x)$ be
the span of the $f_i$ with $x_i<s$; triples have the \emph{same flags} if their three families
$\Lambda_s$ agree for all $s$. Put $\nrm\Phi^2=\sum_ix_i^2+\sum_ay_a^2+\sum_bz_b^2$.

(a) The implication in $(\ast)$ is equivalent to $u^{\mathsf T}A(c)w=0$ whenever $s+s'+s''\le1$,
$c\in\Lambda_s(e,x)$, $u\in\Lambda_{s'}(r,y)$, $w\in\Lambda_{s''}(q,z)$: one direction is trilinearity, and
for the other, if $x_i+y_a+z_b<1$, take $\delta=(1-x_i-y_a-z_b)/3$, $s=x_i+\delta$, $s'=y_a+\delta$,
$s''=1-s-s'$. As $\dim\Lambda_s(f,x)=\card{\{i:x_i<s\}}$, equal flags give equal multisets of weights; so
triples with the same flags have the same cost and norm, and feasibility passes between them.

(b) Two chains of subspaces of a finite-dimensional space have a common adapted basis, one such that
every member is spanned by the basis vectors it contains. By induction on the dimension, take a line
$\lambda$ in the least nonzero member of the second chain (any line if there is none), pass to the quotient
by $\lambda$, and lift each adapted vector of the quotient from the smallest member of the first chain
containing its image modulo $\lambda$ (from the whole space if there is none); these lifts together with a
generator of $\lambda$ form the basis. Membership in the members of the second chain is preserved, since
every nonzero member of that chain contains $\lambda$.
Given $(f,x)$ and $(f',x')$ on one space, take a basis $g$ adapted to both chains of strict lower flags and
give $g_h$ the least weight $v$ of $x$ with $g_h\in\spn\{f_i:x_i\le v\}$; a nonzero vector lies in
$\Lambda_s(f,x)$ exactly when this level is $<s$, so $g$ with these weights has the flags of $(f,x)$, and
likewise for $x'$. Hence any two triples have triples on common bases with the same flags.

(c) Over $E$ there are finitely many triples of bases, and for fixed bases the feasible weights form a
compact set: an implication of $(\ast)$ with nonzero entry reads $x_i+y_a+z_b\ge1$, and the cost bounds
the weights. So some feasible $\Phi$ has $\nrm\Phi\le\nrm\Theta$ for every feasible $\Theta$.

(d) If $\Psi$ is feasible and $\nrm\Psi\le\nrm\Phi$, pass by (a) and (b) to feasible $\Phi',\Psi'$ on common
bases with the flags and norms of $\Phi,\Psi$. Their midpoint is feasible, since a sum of averaged weights
below $1$ makes the sum of $\Phi'$ or of $\Psi'$ below $1$ and the cost is linear. With $\Delta$ the sum of
squared differences of the weights, $4\nrm{\frac12(\Phi'+\Psi')}^2+\Delta=2\nrm{\Phi'}^2+2\nrm{\Psi'}^2$,
and minimality gives $\Delta=0$; so $\Phi$ and $\Psi$ have the same flags.

(e) Applying $\sigma$ to every entry of every basis vector of $\Phi$ keeps feasibility and the norm, as
$\sigma(u^{\mathsf T}A(c)w)=\sigma(u)^{\mathsf T}A(\sigma(c))\sigma(w)$. By (d) the result has the flags of
$\Phi$, so every $\Lambda_s$ of $\Phi$ is stable under $\sigma$ applied entrywise.

\textit{Step 4: rational parts.} If $U\le E^m$ is stable under $\sigma$, choose $\dim_EU$ coordinates
independent on $U$ and the basis of $U$ that is the identity on them; $\sigma$ moves each basis vector by a
vector of $U$ vanishing on these coordinates, hence by $0$, so the basis has entries in $\Fp p$ (Step~2)
and $U_{\Fp p}=U\cap\Fp p^m$ has $\dim_{\Fp p}U_{\Fp p}\ge\dim_EU$.

\textit{Step 5: rounding.} If $M\in\Fp p^{n\times n}$ and $P,Q\le\Fp p^n$ satisfy $u^{\mathsf T}Mw=0$ for
$u\in P$, $w\in Q$, then $\rk M+\dim P+\dim Q\le2n$: for a complement $Q_1$ of $Q$, $MQ$ lies in the
annihilator of $P$ and $\dim MQ_1\le n-\dim Q$. Let $\Phi$ be the minimiser of Step~3 and $\theta\in\R$,
and let $D',P',Q'$ be the rational parts of $\Lambda_\theta(e,x)$, $\Lambda_{(1-\theta)/2}(r,y)$ and
$\Lambda_{(1-\theta)/2}(q,z)$. By Steps~3(e), 4 and~3(a) their dimensions are at least
$\card{\{i:x_i<\theta\}}$, $\card{\{a:y_a<\frac{1-\theta}2\}}$ and $\card{\{b:z_b<\frac{1-\theta}2\}}$, and
$u^{\mathsf T}A(c)w=0$ for $c\in D'$, $u\in P'$, $w\in Q'$. If $D'=0$, no $x_i$ is below $\theta$. If
$D'\ne0$, the hypothesis of (i) gives
$c\in D'$ with $8C\dim D'<\rk A(c)\le2n-\dim P'-\dim Q'$. In both cases
\begin{equation*}\tag{$\ast\ast$}
8C\,\card{\{i:x_i<\theta\}}\le\card{\{a:y_a\ge\tfrac{1-\theta}2\}}+\card{\{b:z_b\ge\tfrac{1-\theta}2\}} .
\end{equation*}
Put $N=n+1$ and sum $(\ast\ast)$ over $\theta=j/N$, $j=1,\dots,N$. For $x\ge0$, $x<j/N$ holds for at least
$N-Nx$ values of $j$; for $y\ge0$, $(1-j/N)/2\le y$ means $N-j\le2Ny$ with $N-j\in\{0,\dots,N-1\}$, which
holds for at most $2Ny+1$ values. Hence
$8C(Nk-N\sum_ix_i)\le2N(\sum_ay_a+\sum_bz_b)+2n$, and the cost bound in $(\ast)$ turns this into
$4CN\le2n$, while $4CN\ge4n+4$. This contradiction proves (i).

\textit{Step 6: bilinear forms.} Let $A_l$ be the matrix of a basis $\beta_l$ of $B$ in a basis $w$ of
$W$, so that $\sum_lc_l\beta_l$ has rank $\rk A(c)$; slope $>1280$ is then the hypothesis of (i) with
$C=160$. As base change keeps linear independence, the map $c\mapsto\sum_lc_l(\beta_l)_{\overline{\Fp p}}$
is an isomorphism of $\overline{\Fp p}^{\,k}$ onto the span in (ii), and the form at $c$ has matrix $A(c)$
in the basis $1\otimes w_i$, so (i) gives (ii).
\end{proof}

\section{Dimension of the common zero set}\label{sec:quadrics}

This section bounds the dimension of the common zero set of the $10b$ quadrics $\beta_i(x_a,x_c)$,
$a<c$ in $\nset5$, attached to $b$ independent bilinear forms of a space of slope $>160$ over an
algebraically closed field (\cref{prop:descent}).

Let $K$ be a field and $\tau$ a finite set. A \emph{pencil} is a family $M=(M_l)_{l\in\nset m}$ of
matrices in $K^{\tau\times\tau}$, and $M(v)=\sum_lv_lM_l$ for $v\in K^m$. It has \emph{slope $>c$},
$c\in\N$, if every nonzero subspace $D\le K^m$ contains some $v$ with $c\dim D<\rk M(v)$. For a
finite set $\sigma$ and $A\in K^{\sigma\times\sigma}$ put $q_A=\sum_{i,j\in\sigma}A_{ij}X_iX_j$ in
$K[X_i:i\in\sigma]$; as $\partial_iq_A=((A+A^{\top})X)_i$ in every characteristic, the pencil
$(A_l+A_l^{\top})_l$ is called the \emph{polar pencil} of $(A_l)_l$. For a field extension $\Omega$ of
$F$, a matrix over $F$ is read over $\Omega$ entrywise, and for $u\in\Omega^m$, $F[u]\subseteq\Omega$
is the $F$-algebra generated by $u_0,\dots,u_{m-1}$ and $\trdeg_FF[u]$ its transcendence degree.

\subsection{The polar pencil of the pair quadrics}\label{sec:quadrics-polar}

Let $V$ be a $K$-vector space with a basis $(e_k)_{k\in\iota}$, $\iota$ finite, and list the ten
pairs $a_j<c_j$ of $\nset5$, $j\in\nset{10}$, lexicographically. For a bilinear form $\beta$ on $V$ let
$Q_j(\beta)\in K^{(\nset5\times\iota)\times(\nset5\times\iota)}$ have entry $\beta(e_k,e_l)$ at
$((a_j,k),(c_j,l))$ and $0$ elsewhere, so that $q_{Q_j(\beta)}=\sum_{k,l}\beta(e_k,e_l)X_{a_j,k}X_{c_j,l}$
is $\beta(x_{a_j},x_{c_j})$ in coordinates. For $\beta_0,\dots,\beta_{b-1}$ put
$Q_{i+bj}=Q_j(\beta_i)$, $t=i+bj\in\nset{10b}$. The polar matrix $Q_t+Q_t^{\top}$ is supported in two
blocks, $(a_j,c_j)$ and its mirror $(c_j,a_j)$, and a combination of polar matrices shows in the block
$(a_j,c_j)$ the Gram matrix of one combination of the $\beta_i$:
\[
\Bigl(\sum_{t\in\nset{10b}}v_t\,(Q_t+Q_t^{\top})\Bigr)_{(a_j,k),(c_j,l)}
=\sum_{i<b}v_{i+bj}\,\beta_i(e_k,e_l)\qquad(v\in K^{10b}).
\]
A parameter space $D\le K^{10b}$ is spread over ten blocks, and passing to one block that keeps a
tenth of $\dim D$ costs the factor ten between $160$ and $16$.

\begin{lemma}\label{lem:polar}
\begin{enumerate}[label=(\roman*)]
\item Let $B$ be a space of bilinear forms on $V$ of slope $>160$ (in the sense defined before
\cref{prop:regularise}) and $\beta_0,\dots,\beta_{b-1}\in B$ linearly independent. Then the polar
pencil of $(Q_t)_{t\in\nset{10b}}$ has slope $>16$.
\item Let $F$ be an algebraically closed field, $\Omega$ a field extension of $F$, and $M$ a pencil in
$F^{\tau\times\tau}$ of slope $>c$. Then $M$ read over $\Omega$ has slope $>c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $Q_{i+bj'}$ is supported in the block $(a_{j'},c_{j'})$, its transpose in
$(c_{j'},a_{j'})$, and $a_{j'}<c_{j'}$, only the terms with $j'=j$ meet the block $(a_j,c_j)$; this
gives the display above, a Gram matrix of rank $\rk\gamma_j(v)$, $\gamma_j(v)=\sum_iv_{i+bj}\beta_i$.
For $D\ne0$ the maps $\rho_j(v)=(v_{i+bj})_{i<b}$ are jointly injective on $D$, so
$\dim D\le10\dim\rho_j(D)$ for some $j$. By independence, $x\mapsto\sum_ix_i\beta_i$ maps
$\rho_j(D)\ne0$ onto a subspace of $B$ of the same dimension, which contains some $\gamma_j(v)$,
$v\in D$, with $16\dim D\le160\dim\rho_j(D)<\rk\gamma_j(v)$; a submatrix has no larger rank.

(ii) Let the rows of $\beta\in\Omega^{t\times m}$ be a basis of $D\le\Omega^m$, $t>0$. As $F$ is
algebraically closed, the Nullstellensatz specialises $\beta$ to $\alpha\in F^{t\times m}$ on which every
polynomial over $F$ vanishing at $\beta$ vanishes and a $t$-minor nonzero at $\beta$ stays nonzero. Slope
over $F$, applied to the $t$-dimensional span of the rows of $\alpha$, gives $s\in F^t$ with
$ct<\rk M(\sum_is_i\alpha_i)$, and as the minors of
$\sum_l(\sum_is_iX_{il})M_l$ vanishing at $\beta$ vanish at $\alpha$, also $ct<\rk M(\sum_is_i\beta_i)$.
\end{proof}

\subsection{Rank and transcendence degree}\label{sec:quadrics-trdeg}

\begin{lemma}\label{lem:trdeg}
Let $F$ and $\Omega$ be fields in one universe, $\Omega$ an extension of $F$.
\begin{enumerate}[label=(\roman*)]
\item Let $\sigma$ be a finite set, $\xi\in\Omega^\sigma$, and $g_0,\dots,g_{r-1}\in F[X_i:i\in\sigma]$
with $g_k(\xi)=0$ for all $k$ and with gradients $\nabla g_k(\xi)=((\partial_ig_k)(\xi))_{i\in\sigma}$
linearly independent over $\Omega$. Then $\trdeg_FF[\xi]$ is a natural number $s$ with
$s+r\le\card\sigma$.
\item Let $M$ be a pencil in $F^{\tau\times\tau}$, $M=(M_k)_{k\in\nset m}$, whose reading over $\Omega$
has slope $>8$, and let $0\ne u\in\Omega^m$. Then $\trdeg_FF[u]$ is a natural number $s$ with
$4s<\rk M(u)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For the kernel $\mathfrak p$ of evaluation at $\xi$ on $F[X]=F[X_i:i\in\sigma]$, the maximal ideal
of the regular local ring $F[X]_{\mathfrak p}$ is generated by $\hgt\mathfrak p$ elements $t_k$ of
$\mathfrak p$, so each $g\in\mathfrak p$ has a multiple $cg$, $c\notin\mathfrak p$, in the ideal of the
$t_k$, and the product rule at $\xi$, where $c(\xi)\ne0$, puts $\nabla g(\xi)$ in the span of the
$\nabla t_k(\xi)$; hence $r\le\hgt\mathfrak p$. With $\hgt\mathfrak p+\dim F[X]/\mathfrak p\le\card\sigma$ and
$\dim F[X]/\mathfrak p=\trdeg_FF[\xi]$ (Noether normalisation) this gives $s+r\le\card\sigma$.

(ii) Tangent directions. For $g\in F[X_0,\dots,X_{m-1}]$ and $w\in\Omega^m$ write
$\partial_wg=\sum_kw_k(\partial_kg)(u)$, a derivation at $u$ with $\partial_wX_k=w_k$. The gradients
$\nabla g(u)$ of all $g$ with $g(u)=0$ span a subspace with a basis $\nabla g_0(u),\dots,\nabla g_{r-1}(u)$
of such gradients, and (i) shows that $s=\trdeg_FF[u]$ is a natural number with $s+r\le m$. The common
kernel $H\le\Omega^m$ of $w\mapsto\partial_wg_i$, $i<r$, has $\dim H\ge m-r\ge s$, and $\partial_wg=0$
for all $w\in H$ and all $g$ with $g(u)=0$.

Rank along a tangent direction. Let $w$ satisfy $\partial_wg=0$ whenever $g(u)=0$, and let
$j=\rk M(u)$; we show $\rk M(w)\le2j$. For $G=\sum_kX_kM_k$ over $F[X]$, entrywise evaluation at $u$
gives $M(u)$ and entrywise $\partial_w$ gives $M(w)$. Choose rows $I$ and columns $J$ of size $j$ with
$\det M(u)_{IJ}\ne0$, and put $d=\det G_{IJ}$, $U=G_{\tau J}\adj(G_{IJ})$, $V=G_{I\tau}$. A matrix $N$ of
rank $j$ with $\det N_{IJ}\ne0$ satisfies $\det(N_{IJ})\,N=N_{\tau J}\adj(N_{IJ})\,N_{I\tau}$, since its
columns $J$ span its column space. For $N=M(u)$ this says that every entry of $dG-UV$ vanishes at $u$,
so its $\partial_w$ vanishes; the product rule and $d(u)M(u)=U(u)V(u)$ give
\[
d(u)\,M(w)=\Bigl(\partial_w(U)-\frac{\partial_w(d)}{d(u)}\,U(u)\Bigr)V(u)+U(u)\,\partial_w(V).
\]
Here $V(u)$ has $j$ rows and $U(u)$ has $j$ columns, so each summand has rank at most $j$; as
$d(u)\ne0$, rank subadditivity gives $\rk M(w)\le2j$.

Conclusion. If $H=0$ then $s=0$, and slope $>8$ on the line $\Omega u\ne0$ gives $\lambda\in\Omega$ with
$8<\rk(\lambda M(u))\le\rk M(u)$. If $H\ne0$, slope gives $w\in H$ with $8\dim H<\rk M(w)\le2\rk
M(u)$, so $4s\le4\dim H<\rk M(u)$.
\end{proof}

\subsection{Compressed zero sets}\label{sec:quadrics-zero}

The bound is proved at a generic point $\xi$ of each component of the zero set. If the gradients
at $\xi$ are dependent, a relation $u$ among them puts $\xi$ in the kernel of a combination $N$ of the
polar matrices, of codimension $j=\rk N$ and defined over a field generated by $u$; the argument
continues on that kernel, whence the compression $P$ and the changing ground field in the statement,
and \cref{lem:trdeg}(ii), $4\trdeg_FF[u]<j$, pays for adjoining $u$.

\begin{proposition}\label{prop:quadrics}
Let $\sigma$ be a finite set, $h=\card\sigma$ and $m\in\N$.
\begin{enumerate}[label=(\roman*)]
\item Let $n\in\N$, let $F$ and $\Omega$ be algebraically closed fields in the fixed universe of
\cref{sec:defs}, $\Omega$ an extension of $F$, let $A_0,\dots,A_{m-1}\in F^{\sigma\times\sigma}$ have polar pencil of slope $>16$,
let $P\in F^{\sigma\times n}$ have rank $n$, and let $\eta\in\Omega^n$ satisfy
$(P\eta)^{\top}A_l\,(P\eta)=0$ for all $l<m$. Then $\trdeg_FF[\eta]$ is a natural number $s$ with
\[
4s+4m\le3h+n.
\]
\item Let $K$ be an algebraically closed field in the fixed universe of \cref{sec:defs}
and let $A_0,\dots,A_{m-1}\in K^{\sigma\times\sigma}$
have polar pencil of slope $>16$. Then
\[
\dim K[X_i:i\in\sigma]/(q_{A_0},\dots,q_{A_{m-1}})+m\le h,
\]
where $\dim$ is the Krull dimension and the zero ring has dimension $-\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) We use strong induction on $n$, for all $F,\Omega,\sigma,m,A,P,\eta$ at once. Matrices over $F$
are read over $\Omega$ where $\eta$ enters. Since $P$ has rank $n$, $n\le h$.

Splitting the parameters. For $v\in F^m$ put $L(v)=P^{\top}\bigl(\sum_lv_l(A_l+A_l^{\top})\bigr)P$ and
$\rho(v)=\rk L(v)$, so $\rho(0)=0$ and $\rho(v+w)\le\rho(v)+\rho(w)$. Among the subspaces
$D\le F^m$ with $\rho\le8\dim D$ on $D$ (the zero space is one) choose $D_0$ of greatest dimension
$a$, and a complement $E'$. Every nonzero $D\le E'$ contains $v$ with $8\dim D<\rho(v)$: otherwise
$D_0\oplus D$ has dimension $a+\dim D$ and $\rho(y+z)\le8a+8\dim D$ for $y\in D_0$ and $z\in D$, against the choice of
$D_0$.

The bound $4a+n\le h$. It is clear if $a=0$. If $a>0$, slope $>16$ gives $v\in D_0$ with
$16a<\rk N$, $N=\sum_lv_l(A_l+A_l^{\top})$. Sylvester's inequality $\rk X+\rk Y\le\rk XY+k$, for $X$
with $k$ columns, applied to $N\cdot P$ and to $P^{\top}\cdot NP$ gives $\rk N\le\rk(P^{\top}NP)+2(h-n)$,
and $\rk(P^{\top}NP)=\rho(v)\le8a$. Hence $8a<2(h-n)$, so $4a+n\le h$.

The compressed quadrics. Let $c_0,\dots,c_{m'-1}$ be a basis of $E'$, so $a+m'=m$, and put
$B_k=P^{\top}(\sum_l(c_k)_lA_l)P\in F^{n\times n}$. Then $\sum_ku_k(B_k+B_k^{\top})=L(\sum_ku_kc_k)$,
and as $u\mapsto\sum_ku_kc_k$ maps each nonzero $D\le F^{m'}$ isomorphically into $E'$, the polar
pencil of $(B_k)_k$ has slope $>8$ over $F$, hence over $\Omega$ by \cref{lem:polar}(ii). Moreover
$\eta^{\top}B_k\eta=0$, and the gradient of $q_{B_k}$ at $\eta$ is $(B_k+B_k^{\top})\eta$; let
$J\in\Omega^{n\times m'}$ have these columns.

Independent gradients. If $J$ is injective, \cref{lem:trdeg}(i) for $g_k=q_{B_k}$ gives $s+m'\le n$.
Then $4s+4m=4s+4m'+4a\le4n+(h-n)\le3h+n$.

A relation. Otherwise let $0\ne u\in\Omega^{m'}$ with $Ju=0$, that is $N_u\eta=0$ for
$N_u=\sum_ku_k(B_k+B_k^{\top})$. By \cref{lem:trdeg}(ii), $s_u=\trdeg_FF[u]$ satisfies
$4s_u<j=\rk N_u\le n$. Let $K_1\le\Omega$ be the algebraic closure in $\Omega$ of $F(u)$; it is
algebraically closed with $\trdeg_FK_1=s_u$. The matrix $N_u$ has entries in $K_1$ and rank $j$ there,
so a basis of its kernel over $K_1$ forms $R\in K_1^{n\times(n-j)}$ of rank $n-j$ whose columns span the
kernel over $\Omega$ as well, and $\eta=R\eta'$ for some $\eta'\in\Omega^{n-j}$. Now apply the induction hypothesis at $n-j<n$ to the original $m$ quadrics
$A_l$ read over $K_1$, whose polar pencil has slope $>16$ by \cref{lem:polar}(ii), to the compression
$PR\in K_1^{\sigma\times(n-j)}$, of rank $\rk R=n-j$ by Sylvester's inequality, and to $\eta'$, with
$PR\eta'=P\eta$. This gives $s_1=\trdeg_{K_1}K_1[\eta']$ with $4s_1+4m\le3h+n-j$. As
$F[\eta]\subseteq K_1[\eta']$, additivity of transcendence degree in $F\subseteq K_1\subseteq K_1[\eta']$
gives $s\le s_u+s_1$, hence $4s+4m<j+3h+n-j=3h+n$.

(ii) For a prime $\mathfrak p$ of $K[X]=K[X_i:i\in\sigma]$ containing the $q_{A_l}$, let $\xi$ be the
image of $X$ in an algebraic closure $\Omega$ of the fraction field of $K[X]/\mathfrak p$, a generic point
of $\mathfrak p$ with $\dim K[X]/\mathfrak p=\trdeg_KK[\xi]$ by Noether normalisation. Part (i) with
$n=h$ and $P$ the identity, columns indexed through a bijection $\nset h\to\sigma$, gives
$\dim K[X]/\mathfrak p+m\le h$, and $\dim K[X]/(q_{A_0},\dots,q_{A_{m-1}})$ is the supremum of these
coheights.
\end{proof}

\section{Relations among pairs and matchings}\label{sec:relations}

This section converts \cref{prop:quadrics} into uniqueness statements for five-linear forms, which
\cref{sec:lifts} uses to choose symmetric coefficients.

\subsection{Pair and matching expansions}\label{sec:relations-expansions}

Let $F$ be a field, $W$ an $F$-vector space and $\beta=(\beta_i)_{i<b}$ bilinear forms on $W$. List
the ten pairs $A=\{a<c\}\subseteq\nset5$ lexicographically, write $A^c=\{c_0<c_1<c_2\}$, and put
$\beta_i(h_A)=\beta_i(h_a,h_c)$ and $h_{A^c}=(h_{c_0},h_{c_1},h_{c_2})$ for $h\in W^5$. For $k\in\nset3$
let $k'<k''$ be the two other elements of $\nset3$. For trilinear forms $G=(G_{A,i})$ on $W$ and
linear forms $\lambda=(\lambda_{k,i})_{k<3,\,i<b}$ in $\dual W$ put
\[
E(G)(h)=\sum_{A}\sum_{i<b}\beta_i(h_A)\,G_{A,i}(h_{A^c}),\qquad
L(\lambda)(v)=\sum_{k<3}\sum_{i<b}\beta_i(v_{k'},v_{k''})\,\lambda_{k,i}(v_k),
\]
for $h\in W^5$ and $v\in W^3$, and let $H=\im L$, a space of trilinear forms on $W$. A \emph{matching}
$x=(A,A';t)$ consists of disjoint pairs $A,A'$ with $\min(A\cup A')\in A$ and the remaining slot $t$;
there are fifteen. For $y=(y_{x,i,j})$ in $\dual W$, $x$ a matching and $i,j<b$, put
\[
J(y)(h)=\sum_{x=(A,A';t)}\ \sum_{i,j<b}\beta_i(h_A)\,\beta_j(h_{A'})\,y_{x,i,j}(h_t).
\]
Rank, slope and flip-stability are as defined before \cref{prop:regularise}, and $q_A$ and the slope
of a pencil as at the start of \cref{sec:quadrics}.

A matching term arises from $E$ in two ways. For $x=(01,23;4)$,
\[
\beta_i(h_0,h_1)\,\beta_j(h_2,h_3)\,y(h_4)=\beta_i(h_{01})\,G(h_2,h_3,h_4)=\beta_j(h_{23})\,G'(h_0,h_1,h_4)
\]
with $G(v)=\beta_j(v_0,v_1)y(v_2)$ and $G'(v)=\beta_i(v_0,v_1)y(v_2)$, and both $G$ and $G'$ lie in $H$
(take $\lambda_{2,j}=y$, respectively $\lambda_{2,i}=y$, and all other $\lambda_{k,l}=0$). So the
coefficients of $E(G)$ are determined at best modulo $H$, and $E$ of an $H$-valued family is a
matching sum. \Cref{prop:matchings} shows that nothing more is lost: modulo $H$ the coefficients
are determined by $E(G)$ up to a matching sum, and a matching sum has unique coefficients.

\subsection{Weak regularity}\label{sec:relations-regular}

A list $f_0,\dots,f_{m-1}$ in a commutative ring $R$ is \emph{weakly regular} if for every $t<m$
multiplication by $f_t$ is injective on $R/(f_0,\dots,f_{t-1})$; $\dim$ is the Krull dimension as in
\cref{prop:quadrics}(ii).

\begin{lemma}\label{lem:regular}
\begin{enumerate}[label=(\roman*)]
\item Let $K$ be a field, $\sigma$ a finite set in the universe of $K$ and $f_0,\dots,f_{m-1}\in K[X_s:s\in\sigma]$ homogeneous
of positive degrees with $\dim K[X_s:s\in\sigma]/(f_0,\dots,f_{m-1})+m\le\card\sigma$. Then
$f_0,\dots,f_{m-1}$ is weakly regular.
\item Let $K$ be an algebraically closed field and $\sigma$ a finite set, both in the fixed universe of \cref{sec:defs}, and
$A_0,\dots,A_{m-1}\in K^{\sigma\times\sigma}$ with polar pencil of slope $>16$. Then
$q_{A_0},\dots,q_{A_{m-1}}$ is weakly regular in $K[X_s:s\in\sigma]$.
\item Let $K$ be an algebraically closed field and $\iota$ a finite set in the fixed universe of \cref{sec:defs}, $V$ a finite-dimensional $K$-vector space with a basis
$(e_k)_{k\in\iota}$, $B$ a space of bilinear forms on $V$ of slope $>160$ and
$\beta_0,\dots,\beta_{b-1}\in B$ linearly independent. Then the \emph{pair quadrics}
$q_{Q_0},\dots,q_{Q_{10b-1}}$ of \cref{sec:quadrics-polar} are weakly regular in $K[X_{a,k}:a\in\nset5,k\in\iota]$.
\item Let $p$ be a prime, $W$ a finite-dimensional $\Fp p$-vector space with the basis indexed by
$\nset{\dim W}$ fixed for each such space, $B$ a space of bilinear forms on $W$ of slope $>1280$
and $\beta_0,\dots,\beta_{b-1}\in B$ linearly independent. Then the pair quadrics of $\beta$
with respect to this basis are weakly regular over $\Fp p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) In the localisation $A$ at the ideal $\mathfrak m$ of polynomials without constant term, the
variables form a regular sequence of length $\card\sigma$ in the maximal ideal, which contains the $f_t$, and
contraction of prime chains gives $\dim A/(f)A\le\dim K[X]/(f)$. So the $f_t$ are weakly regular in
$A$ by the local criterion: if a finite module $M$ over a Noetherian local ring has a regular sequence
of length $l$ in the maximal ideal, and $f_0,\dots,f_{m-1}$ lie in that ideal with
$\dim\supp(M/(f)M)+m\le l$, then $f_0,\dots,f_{m-1}$ is weakly regular on $M$. Regularity descends
to $K[X]$ by homogeneity: if $sg\in I=(f_0,\dots,f_{t-1})$, $s(0)\ne0$, and $g_d$ is the first
homogeneous component of $g$ outside $I$, then the degree $d$ component $s(0)g_d$ of
$s(g-\sum_{e<d}g_e)$ lies in the homogeneous ideal $I$.
(ii) is (i) with \cref{prop:quadrics}(ii), and (iii) is (ii) with \cref{lem:polar}(i). (iv) By
\cref{prop:descent}(ii) and part (iii) above the pair quadrics of the base changes of the $\beta_i$, which stay
independent, are weakly regular over $\overline{\Fp p}$, and they are those of $\beta$. An $\Fp p$-linear
$\pi\colon\overline{\Fp p}\to\Fp p$ with $\pi(1)=1$, applied to coefficients, maps extended prefix ideals
into prefix ideals, so injectivity descends.
\end{proof}

\subsection{First relations}\label{sec:relations-first}

\begin{proposition}\label{prop:firstrel}
Let $G=(G_{A,i})$ be trilinear forms on $W$, indexed by the ten pairs $A$ and $i<b$, with $E(G)=0$.
\begin{enumerate}[label=(\roman*)]
\item If $W$ has a basis indexed by a finite set and the pair quadrics of $\beta$ with respect to
it are weakly regular in $F[X_{a,k}]$, then $G_{A,i}\in H$ for all $A$ and $i$.
\item If $F=\Fp p$ for a prime $p$, $W$ is finite-dimensional, $B$ is a flip-stable space of
bilinear forms on $W$ of slope $>1280$, and $\beta_0,\dots,\beta_{b-1}\in B$ are linearly independent
and span $B$, then $G_{A,i}\in H$ for all $A$ and $i$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use the following statement on syzygies of a weakly regular sequence $f_0,\dots,f_{n-1}$ in a
commutative ring: if $\sum_{t<n}f_tg_t=0$, then every $g_t$ lies in $(f_0,\dots,f_{n-1})$ (induction
on $n$, using injectivity of $f_{n-1}$ modulo $(f_0,\dots,f_{n-2})$).

\textit{A polynomial identity.} Let $(e_k)_{k\in\iota}$ be the basis in (i) and, for $h\in W^5$, let
$x(h)\in F^{\nset5\times\iota}$ have entry at $(a,k)$ the $k$-th coordinate of $h_a$; every point of
$F^{\nset5\times\iota}$ is some $x(h)$. Put $q_{A,i}=\sum_{k,l}\beta_i(e_k,e_l)X_{a,k}X_{c,l}$ for
$A=\{a<c\}$, the pair quadric $q_{Q_{i+bj}}$ when $A$ is the $j$-th pair, and
\[
g_{A,i}=\sum_{\kappa\colon\nset3\to\iota}G_{A,i}(e_{\kappa_0},e_{\kappa_1},e_{\kappa_2})\,
X_{c_0,\kappa_0}X_{c_1,\kappa_1}X_{c_2,\kappa_2},\qquad A^c=\{c_0<c_1<c_2\}.
\]
By multilinearity $q_{A,i}(x(h))=\beta_i(h_A)$ and $g_{A,i}(x(h))=G_{A,i}(h_{A^c})$, so
$P=\sum_{A,i}q_{A,i}g_{A,i}$ satisfies $P(x(h))=E(G)(h)=0$ for all $h$. Give $X_{a,k}$ the weight
$\mathbf 1_a\in\N^5$, the unit vector at $a$. Then $q_{A,i}$ is weighted homogeneous of weight
$\mathbf 1_a+\mathbf 1_c$ and $g_{A,i}$ of weight $w_A=\mathbf 1_{c_0}+\mathbf 1_{c_1}+\mathbf 1_{c_2}$,
so $P$ is weighted homogeneous of weight $(1,1,1,1,1)$. As the exponent of $X_{a,k}$ in a monomial is
at most the $a$-th entry of its weight, $P$ has degree at most one in each variable, and a polynomial
of degree at most one in each variable that vanishes on $\{0,1\}^{\nset5\times\iota}$ is zero. Hence
$P=0$.

\textit{Projection.} By the statement on syzygies, applied in the order of the pair quadrics,
$g_{A,i}=\sum_{A',i'}c_{A',i'}q_{A',i'}$ for some polynomials $c_{A',i'}$. Take the weighted
homogeneous components of weight $w_A$ on both sides; $g_{A,i}$ is its own component. For a pair
$A'=\{a'<c'\}$, the component of weight $w_A$ of $c\,q_{A',i'}$ is $c^{(u)}q_{A',i'}$, where $c^{(u)}$
is the component of $c$ of weight $u$ with $u+\mathbf 1_{a'}+\mathbf 1_{c'}=w_A$, if such $u\in\N^5$
exists, and zero otherwise, since all weights are nonnegative. Such $u$ exists exactly when
$A'\subseteq A^c$, that is $A'=\{c_{k'},c_{k''}\}$ for one $k\in\nset3$, and then $u=\mathbf 1_{c_k}$.
A polynomial of weight $\mathbf 1_{c_k}$ is a linear form in the $X_{c_k,\kappa}$, $\kappa\in\iota$; let
$\lambda_{k,i'}\in\dual W$ be the linear form with the same coefficients in the coordinates of $W$,
taken from the component of weight $\mathbf 1_{c_k}$ of $c_{\{c_{k'},c_{k''}\},i'}$. For $v\in W^3$
choose $h$ with $h_{A^c}=v$ and evaluate the components at $x(h)$: the left side gives $G_{A,i}(v)$
and the right side
\[
\sum_{k<3}\sum_{i'<b}\beta_{i'}(v_{k'},v_{k''})\,\lambda_{k,i'}(v_k)=L(\lambda)(v).
\]
So $G_{A,i}=L(\lambda)\in H$, proving (i).

(ii) By \cref{lem:regular}(iv) the hypothesis of (i) holds for the basis of $W$ fixed there.
\end{proof}

\subsection{Uniqueness for the fifteen matchings}\label{sec:relations-matchings}

For a pair $A$ and $k\in\nset3$ let $x(A,k)$ be the matching formed by $A$, the pair
$A^c\setminus\{c_k\}$ and the slot $c_k$. Every matching $(A,A';t)$ arises exactly twice, as
$x(A,k)$ and as $x(A',k')$, where $k$ and $k'$ are the positions of $t$ in the increasing
enumerations of $A^c$ and $A'^c$; so the thirty pairs $(A,k)$ correspond bijectively to the fifteen
matchings with one of their two pairs distinguished.

\begin{proposition}\label{prop:matchings}
\begin{enumerate}[label=(\roman*)]
\item Let $\lambda_{A,i}=(\lambda_{A,i,k,j})_{k<3,\,j<b}$ be families in $\dual W$, for the ten pairs $A$
and $i<b$. Then $E\bigl((L(\lambda_{A,i}))_{A,i}\bigr)=J(y)$, where
$y_{x,i,j}=\lambda_{A,i,k,j}+\lambda_{A',j,k',i}$ for $x=(A,A';t)$ with $k,k'$ as above.
\item Let $F$, $W$, $B$ and $\beta$ be as in \cref{prop:firstrel}(ii). Then for every family
$G=(G_{A,i})$ of trilinear forms on $W$ and every family $y=(y_{x,i,j})$ in $\dual W$:
\begin{enumerate}[label=(\alph*)]
\item if $E(G)=J(y)$, then $G_{A,i}\in H$ for all $A$ and $i$;
\item if $J(y)=0$, then $y=0$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
\textit{(i)} Expanding $L$, $E\bigl((L(\lambda_{A,i}))\bigr)(h)$ is the sum over $A$, $i$, $k$ and $j$ of
$\beta_i(h_A)\,\beta_j(h_{c_{k'}},h_{c_{k''}})\,\lambda_{A,i,k,j}(h_{c_k})$, a term of the matching
$x(A,k)$, with $c_{k'}<c_{k''}$ in the order of that pair. If $A$ is the first pair of $x=x(A,k)$, the
term is $\beta_i(h_A)\beta_j(h_{A'})\lambda_{A,i,k,j}(h_t)$, the first summand of $y_{x,i,j}$ in $J(y)$.
If $A$ is the second pair of $x=(A'',A;t)$, the term is $\beta_j(h_{A''})\beta_i(h_A)
\lambda_{A,i,k,j}(h_t)$, the second summand of $y_{x,j,i}$. By the bijection above every summand of
every $y_{x,i,j}$ occurs exactly once.

\textit{(ii)} \Cref{prop:firstrel}(ii) supplies the hypothesis of \cref{prop:quartic}, and slope
$>1280$ implies slope $>4$.
\end{proof}

\section{Restoring symmetry and proving Theorem A}\label{sec:lifts}


This section writes a symmetric form $T=E(G)$, with $E$ as in \cref{sec:relations-expansions}, as a
combination of symmetrised products. Symmetry of $T$ fixes the coefficients $G_{A,i}$ only modulo
$H$, up to the permutations of their three slots, and averaging over $\Perm3$ divides by six, which is $0$ in characteristic $2$ or $3$; so when
$2\ne0$ we average over the stabiliser $\{1,(0\,1)\}$ of the slot $2$ (\cref{lem:lift}(i)), and when
$2=0$ the transposition $(2\,3)$, which acts on $\{2,3,4\}$ as $(0\,1)$, read on the matching
$(01,23;4)$ gives a representative fixed by this stabiliser without a division, averaged over its
three cosets (\cref{lem:lift}(ii)). \Cref{prop:cost} then groups the symmetric lifts into $2b$
generators at the cost of $3b$ linear forms.

\subsection{Coefficients modulo \texorpdfstring{$H$}{H}}\label{sec:lifts-coefficients}

Let $F$ be a field, $W$ a finite-dimensional $F$-vector space and $B$ a subspace of the bilinear
forms on $W$, and $\beta=(\beta_i)_{i<b}$ a basis of $B$. The pairs
$A\subseteq\nset5$, the expressions $E(G)$ and $L(\lambda)$, the space $H=\im L$, the matchings
$x=(A,B';t)$ and $J(y)$ are those of \cref{sec:relations}, read over $F$; a pair $A=\{a<a'\}$ is
evaluated as $h_A=(h_a,h_{a'})$ and a set of three slots in increasing order. Write
$L(\lambda)=\sum_{k<3}L_k(\lambda_k)$ with $L_k(u)(v)=\sum_i\beta_i(v_{\nset3\setminus\{k\}})u_i(v_k)$,
and $H_k=\im L_k$. The group $\Perm3$ acts on trilinear forms by $(\rho C)(y)=C(y\circ\rho)$; $C$ is
symmetric if and only if $\rho C=C$ for all $\rho$. Flip stability and slope are those of
\cref{sec:pencils}.

\emph{Stability.} If $B$ is flip-stable, then $\rho H_k\subseteq H_{\rho(k)}$ for $\rho\in\Perm3$, so
$\rho H\subseteq H$, since $\rho$ sends $y\mapsto\beta_i(y_{\nset3\setminus\{k\}})u(y_k)$ to the same
expression at $\rho(k)$ with $\beta_i$ or $\beta_i^{\flip}\in B$ in place of $\beta_i$. If moreover $B$ has
slope $>\Lambda$ for an integer $\Lambda\ge2$, then $L$ is injective by test (1) in the proof of
\cref{prop:quartic}, so the sum $H_0+H_1+H_2$ is direct.

\emph{Substitution.} Let $B$ be flip-stable and choose $\tau_{ik}\in F$ with
$\beta_i^{\flip}=\sum_k\tau_{ik}\beta_k$. For $\sigma\in\Perm5$ and a pair $A=\{a<a'\}$ let $\sigma A$ be
the image pair, put $\epsilon^{\sigma,A}_{ik}=\delta_{ik}$ if $\sigma(a)<\sigma(a')$ and
$\epsilon^{\sigma,A}_{ik}=\tau_{ik}$ otherwise, and let $\rho_{\sigma,A}\in\Perm3$ be given by
$\sigma(c_m)=c'_{\rho_{\sigma,A}(m)}$, where $c_0<c_1<c_2$ and $c'_0<c'_1<c'_2$ list $A^c$ and
$(\sigma A)^c$. Then $\beta_i(h_{\sigma(a)},h_{\sigma(a')})=\sum_k\epsilon^{\sigma,A}_{ik}\beta_k(h_{\sigma A})$ and
$G((h\circ\sigma)_{A^c})=(\rho_{\sigma,A}G)(h_{(\sigma A)^c})$; reindexing by $A\mapsto\sigma A$ gives
\[
E(G)(h\circ\sigma)=E(\sigma_*G)(h),\qquad
(\sigma_*G)_{\sigma A,k}=\sum_i\epsilon^{\sigma,A}_{ik}\,\rho_{\sigma,A}G_{A,i}.
\tag{S1}
\]
In the same way $J(y)(h\circ\sigma)=J(\sigma_*y)(h)$, where for $x=(A,B';t)$ the matching $\sigma x$ has
the pairs $\sigma A,\sigma B'$ and the singleton $\sigma(t)$, and
$(\sigma_*y)_{\sigma x,a',c'}=\sum_{a,c}\epsilon^{\sigma,A}_{aa'}\epsilon^{\sigma,B'}_{cc'}y_{x,a,c}$, with $a',c'$
exchanged on the right if $\sigma A$ comes second in $\sigma x$.

\emph{Free coordinates.} The basis $\beta$ has \emph{free coordinates} if, for all trilinear $G_{A,i}$
and all $y_{x,k,l}\in\dual W$, $E(G)=J(y)$ implies $G_{A,i}\in H$ for all $A,i$, and $J(y)=0$ implies
$y=0$. Then (S1) gives: if $E(G)$ is symmetric, $(\sigma_*G)_{A,k}-G_{A,k}\in H$ for all $\sigma,A,k$,
by the first property applied to $G-\sigma_*G$ and $y=0$; if $J(y)$ is symmetric, $\sigma_*y=y$.

\emph{Adapted bases.} All basis indices in comparisons with $a$ and $s$ range over $\nset b$. For
$a,s\in\N$, $\beta$ is \emph{adapted at $s$} if $\beta_i$ is symmetric for
$i<s$ and every symmetric $\sum_ic_i\beta_i$ equals $\sum_ic'_i\beta_i$ for some $c'\in F^b$ with
$c'_j=0$ for $j\ge s$; it is \emph{adapted at $(a,s)$} if moreover $a\le s$, $\beta_i(w,w)=0$ for
$i<a$ and $w\in W$, and every symmetric $\sum_ic_i\beta_i$ with $\sum_ic_i\beta_i(w,w)=0$ for all $w$
equals some $\sum_ic'_i\beta_i$ with $c'_j=0$ for $j\ge a$. If $\beta$ is adapted at $s$, then
$\tau_{ik}=\delta_{ik}$ for $i<s$, by independence. We use \emph{dual separation}: if $\beta$ is adapted
at $s$ and $q_i$, $i<b$, are vectors of an $F$-vector space with $\sum_i\tau_{ij}q_i=q_j$ for all $j$,
then $q_j=0$ for $j\ge s$; indeed, for every linear functional $\psi$ the form
$\sum_i\psi(q_i)\beta_i$ is symmetric, its flip being $\sum_k\psi(\sum_i\tau_{ik}q_i)\beta_k$, so $\psi(q_j)=0$ for $j\ge s$ by adaptation and independence.

\needspace{16\baselineskip}
\begin{lemma}\label{lem:lift}
Let $F$, $W$, $B$ and the basis $\beta$ be as in \cref{sec:lifts-coefficients}, and let $B$ be
flip-stable of slope $>\Lambda$ for an integer $\Lambda\ge2$.
\begin{enumerate}[label=(\roman*)]
\item If $2\ne0$ in $F$ and $C$ is a trilinear form on $W$ with $\rho C-C\in H$ for every
$\rho\in\Perm3$, then there is a symmetric trilinear form $C'$ with $C-C'\in H$.
\item Let $\beta$ have free coordinates and be adapted at $s$, let $\beta_i^{\flip}=\sum_k\tau_{ik}\beta_k$
for all $i$, and let $3\ne0$ in $F$. Let $G_{A,i}$ be trilinear forms on $W$ such that $E(G)$ is
symmetric. Then for every $i<s$ there is a symmetric trilinear form $C$ with $G_{01,i}-C\in H$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By the stability paragraph and injectivity of $L$, for $\sigma\in\Perm3$ there is a unique
$\tilde\sigma\lambda$ with $L(\tilde\sigma\lambda)=\sigma L(\lambda)$, and $\sigma\mapsto\tilde\sigma$ is a
linear representation of $\Perm3$ on the families $\lambda=(\lambda_{k,i})$. Let $\pi_k$ keep the
component $k$ of $\lambda$ and set the others to zero; then $\sum_k\pi_k=1$, $\pi_k\pi_j=\delta_{kj}\pi_j$
and $\pi_{\sigma(k)}\tilde\sigma=\tilde\sigma\pi_k$, as $\sigma H_k\subseteq H_{\sigma(k)}$. Define $c(\sigma)$
by $L(c(\sigma))=\sigma C-C$. From $\sigma\sigma'C-C=\sigma(\sigma'C-C)+(\sigma C-C)$,
\[
c(\sigma\sigma')=c(\sigma)+\tilde\sigma c(\sigma').
\]
The stabiliser of $2$ is $K=\{1,(0\,1)\}$, and $\card K=2\ne0$ in $F$. Put
$y=-2^{-1}\sum_{\kappa\in K}\pi_2c(\kappa)$, so $\pi_2y=y$. For $\kappa\in K$,
$\tilde\kappa\pi_2=\pi_2\tilde\kappa$ and $\pi_2\tilde\kappa c(\kappa')=\pi_2c(\kappa\kappa')-\pi_2c(\kappa)$;
summing over $\kappa'\in K$ and reindexing gives $\tilde\kappa y-y=\pi_2c(\kappa)$. For $k<3$ choose
$g_k\in\Perm3$ with $g_k(2)=k$ and put $a=\sum_k(\tilde g_ky-\pi_kc(g_k))$; since $\pi_k\tilde g_ky=\tilde g_ky$,
we have $\pi_ka=\tilde g_ky-\pi_kc(g_k)$. Fix $\sigma$ and $k$, let $j=\sigma^{-1}(k)$ and
$\kappa=g_k^{-1}\sigma g_j\in K$. The cocycle law applied to $g_k\kappa=\sigma g_j$ gives
$c(g_k)+\tilde g_kc(\kappa)=c(\sigma)+\tilde\sigma c(g_j)$, hence
\[
\pi_k\tilde\sigma a=\tilde\sigma\pi_ja=\tilde g_k\tilde\kappa y-\pi_k\tilde\sigma c(g_j)
=\tilde g_ky+\pi_k\tilde g_kc(\kappa)-\pi_k\tilde\sigma c(g_j)=\pi_ka+\pi_kc(\sigma).
\]
Summing over $k$, $c(\sigma)=\tilde\sigma a-a$. Then $C'=C-L(a)$ satisfies
$\sigma C'=C+L(c(\sigma))-L(\tilde\sigma a)=C'$ for every $\sigma$, and $C-C'\in H$.

(ii) We first record, for all pairs $A$, indices $i,k$ and $\rho\in\Perm3$, and without using $3\ne0$,
\[
G_{A,i}-G_{01,i}\in H,\quad \rho G_{01,i}-G_{01,i}\in H,\quad
\sum_i\tau_{ik}G_{01,i}-G_{01,k}\in H,\quad G_{01,i}\in H\ (i\ge s).
\tag{S2}
\]
By free coordinates $(\sigma_*G)_{A,k}-G_{A,k}\in H$ for all $\sigma\in\Perm5$. The permutation sending
$0,1$ to $a<a'$ and $2,3,4$ increasingly to $A^c$ has $(\sigma_*G)_{A,k}=G_{01,k}$ by (S1); the one
fixing $0,1$ with $\sigma(2+m)=2+\rho(m)$ has $(\sigma_*G)_{01,k}=\rho G_{01,k}$; and $(0\,1)$ has
$(\sigma_*G)_{01,k}=\sum_i\tau_{ik}G_{01,i}$. The last claim is dual separation in the quotient by $H$,
applied to the classes of the $G_{01,i}$ and the third claim.

Let $G^*_{A,k}=G_{01,k}$ for $k<s$ and $G^*_{A,k}=0$ for $k\ge s$. By (S2) there are $\lambda^{A,k}$
with $L(\lambda^{A,k})=G_{A,k}-G^*_{A,k}$. \Cref{prop:matchings}(i) gives $E(G)=E(G^*)+J(Y)$, where
$Y_{x,a,c}=\lambda^{A,a}_{m,c}+\lambda^{B',c}_{m',a}$ for $x=(A,B';t)$, with $m,m'$ the positions of $t$
in $A^c,B'^c$ and $\lambda^{A,a}_{m,c}\in\dual W$ the entries of $\lambda^{A,a}$.

Let $\sigma=(2\,3)$. Each $(\sigma_*G^*)_{A,k}-G^*_{A,k}$ lies in $H$: it is the sum of
$(\sigma_*G^*-\sigma_*G)_{A,k}$, which lies in $H$ by (S1) and stability, of
$(\sigma_*G)_{A,k}-G_{A,k}\in H$, and of $G_{A,k}-G^*_{A,k}\in H$. For $A=23$ the permutation reverses
the pair and fixes $0,1,4$, so $(\sigma_*G^*)_{23,k}=\sum_i\tau_{ik}G^*_{23,i}=G^*_{23,k}$, since
$G^*_{23,i}=0$ for $i\ge s$ and $\tau_{ik}=\delta_{ik}$ for $i<s$. Choose $d^{A,k}$ with
$L(d^{A,k})=(\sigma_*G^*)_{A,k}-G^*_{A,k}$ and $d^{23,k}=0$, and let $D$ be formed from $d$ as $Y$ from
$\lambda$, so $E(\sigma_*G^*)=E(G^*)+J(D)$. Symmetry of $E(G)=E(G^*)+J(Y)$ and (S1) give the
identity of functions
\[
E(G^*)+J(Y)=E(\sigma_*G^*)+J(\sigma_*Y)=E(G^*)+J(D)+J(\sigma_*Y),
\]
so $J(D+\sigma_*Y-Y)=0$ and $D+\sigma_*Y=Y$ by free coordinates. At $x_0=(01,23;4)$ the permutation
$\sigma$ fixes $x_0$, keeps $01$ in order and reverses $23$; the slot $4$ has position $2$ in
$\{2,3,4\}$, and $d^{23,c}=0$. Hence, for all $i,c$,
\[
d^{01,i}_{2,c}=Y_{x_0,i,c}-\sum_{c'}\tau_{c'c}Y_{x_0,i,c'}.
\tag{S3}
\]

Now fix $i<s$ and put $C=G_{01,i}=G^*_{01,i}$ and $\theta=(0\,1)\in\Perm3$. The permutation $\sigma$
keeps $01$ in order and $\rho_{\sigma,01}=\theta$, so $(\sigma_*G^*)_{01,i}=\theta C$ and
$\theta C-C=L(d^{01,i})=\omega_0+\omega_1+\omega_2$ with $\omega_k=L_k(d^{01,i}_k)\in H_k$. By (S3) and
$\sum_c\tau_{c'c}\beta_c=\beta_{c'}^{\flip}$,
\[
\omega_2(v)=\sum_c(\beta_c^{\flip}-\beta_c)(v_0,v_1)\,\nu_c(v_2),\qquad \nu_c=-Y_{x_0,i,c}.
\]
As $\theta^2=1$, $\theta(\omega_0+\omega_1+\omega_2)=-(\omega_0+\omega_1+\omega_2)$, that is,
$(\theta \omega_1+\omega_0)+(\theta \omega_0+\omega_1)+(\theta \omega_2+\omega_2)=0$ with summands in $H_0,H_1,H_2$ by stability.
The sum being direct, $\theta \omega_0=-\omega_1$. Since $\theta$ sends $v\mapsto\gamma(v_0,v_1)\nu(v_2)$ to
$v\mapsto\gamma^{\flip}(v_0,v_1)\nu(v_2)$, the form
$a=-\omega_0+\sum_c\beta_c(v_0,v_1)\nu_c(v_2)\in H$ satisfies
$\theta a=\omega_1+\sum_c\beta_c^{\flip}(v_0,v_1)\nu_c(v_2)$, so $\theta a-a=\omega_0+\omega_1+\omega_2=\theta C-C$. Thus
$C_1=C-a$ is fixed by $\theta$, hence by the stabiliser $\{1,\theta\}$ of $2$, and
$\rho C_1-C_1\in H$ for all $\rho$ by (S2) and stability. So $\rho C_1$ depends only on the left coset
of $\rho$; let $q_1,q_2,q_3$ represent the three cosets and $C'=3^{-1}\sum_mq_mC_1$. Every $\rho$
permutes the cosets, so $\rho C'=C'$, and $C-C'=a-3^{-1}\sum_m(q_mC_1-C_1)\in H$; thus $C'$ is the required form.
\end{proof}

\subsection{Classicality, grouping and the cost of order five}

\begin{proposition}\label{prop:cost}
Let $p$ be prime, $V$ a finite-dimensional $\Fp p$-vector space and $B$ a flip-stable subspace of the
bilinear forms on $V$ of slope $>\Lambda$ for an integer $\Lambda\ge2$. Let $\beta=(\beta_i)_{i<b}$ be a
basis of $B$ with free coordinates that is adapted at $(a,s)$, and let
$\beta_i^{\flip}=\sum_k\tau_{ik}\beta_k$ for all $i$. Let $G_{A,i}$ be trilinear forms on $V$ and let
$T\colon V^5\to\Fp p$ be symmetric multilinear with $T(h)=E(G)(h)$ for all $h$. Then $\HS T{5b}$.
\end{proposition}

\begin{proof}
As $E(G)=T$ is symmetric, (S2) holds; its derivation uses neither $3\ne0$ nor $i<s$.

\emph{Symmetric lifts.} There are symmetric trilinear $C_i$, $i<b$, with $C_i=0$ for $i\ge s$ and
$G_{A,i}-C_i\in H$ for all $A,i$. For $i\ge s$ take $C_i=0$, as $G_{01,i}\in H$ by (S2). For $i<s$, if
$2\ne0$ apply \cref{lem:lift}(i) to $G_{01,i}$, whose hypothesis is (S2); otherwise $3=2+1\ne0$ and
\cref{lem:lift}(ii) applies. Then $G_{A,i}-C_i=(G_{A,i}-G_{01,i})+(G_{01,i}-C_i)\in H$.

\emph{The remainder.} For every such family $C$ there are $\nu_{kl}\in\dual V$ with
$\nu_{kl}=\nu_{lk}$, $\nu_{kl}=0$ if $k\ge s$ or $l\ge s$, and
\[
E(G)=E(C)+J(\nu),
\tag{S4}
\]
where $E(C)$ has the coefficient $C_i$ at every pair and $J(\nu)$ the coefficient $\nu$ at every
matching. By \cref{prop:matchings}(i), $E(G)-E(C)=J(Y)$ for some $Y$. By (S1),
$(\sigma_*C)_{\sigma A,k}=\sum_i\epsilon^{\sigma,A}_{ik}\rho_{\sigma,A}C_i=C_k$, since each $C_i$ is symmetric and
$C_i\ne0$ forces $i<s$ and $\tau_{ik}=\delta_{ik}$; so $E(C)$ and hence $J(Y)$ are symmetric, and
$\sigma_*Y=Y$ for every $\sigma$. For $x=(\{j_0<j_1\},\{j_2<j_3\};j_4)$ the permutation sending $j_0,\dots,j_4$ to
$0,\dots,4$ maps $x$ to $x_0=(01,23;4)$ and keeps both pairs in order and in place, so $Y_x=Y_{x_0}$. The
permutation $(0\,2)(1\,3)$ fixes $x_0$ and exchanges its pairs, so $Y_{x_0,l,k}=Y_{x_0,k,l}$; and
$(0\,1)$ fixes $x_0$ and reverses only $01$, so $\sum_k\tau_{kk'}Y_{x_0,k,l}=Y_{x_0,k',l}$. Dual
separation gives $Y_{x_0,k,l}=0$ for $k\ge s$, and by symmetry for $l\ge s$. Take $\nu=Y_{x_0}$.

\emph{The binary classical case.} Let $p=2$ and $T$ be $p$-classical, so
$T(x,x,y_0,y_1,y_2)=0$. In (S4) all active bilinear indices are below $s$; evaluate it at
$(x,x,y_0,y_1,y_2)$. The transposition of the repeated slots pairs the summands in which the two slots
occupy different blocks. Their values agree by symmetry of the active forms and of $\nu$, and their
sums vanish in characteristic two. What remains is
\[
0=\sum_i\beta_i(x,x)C_i(y)+L\bigl(\lambda(x)\bigr)(y),\qquad
\lambda(x)_{k,l}=C_l(x,x,\cdot)+\sum_m\beta_m(x,x)\nu_{ml},
\]
with $\lambda(x)$ independent of $k$. Hence $\sum_i\beta_i(x,x)C_i\in H$ for all $x$. For a linear
functional $\varphi$ on the quotient by $H$ put $c_i=\varphi([C_i])$: then $c_i=0$ for $i\ge s$, so
$\sum_ic_i\beta_i$ is symmetric, and $\sum_ic_i\beta_i(x,x)=\varphi([\sum_i\beta_i(x,x)C_i])=0$. By
adaptation at $(a,s)$ and independence, $c_i=0$ for $i\ge a$. As $\varphi$ is arbitrary, $C_i\in H$
for $i\ge a$. Replacing these $C_i$ by $0$ keeps the properties of the lifts, and the remainder
step gives a new $\nu$ with (S4), for which the displayed identity holds again. Now let $\beta_k(x,x)=0$ for all $k<s$. Then
$\sum_i\beta_i(x,x)C_i=0$, as $\beta_i(x,x)=0$ for $i<a$ and $C_i=0$ for $i\ge a$; injectivity of $L$
gives $C_l(x,x,z)=-\sum_m\beta_m(x,x)\nu_{ml}(z)=0$, since $\beta_m(x,x)=0$ for $m<s$ and $\nu_{ml}=0$
for $m\ge s$. So in this case we may assume
\[
C_l(x,x,z)=0\quad\text{for all }l,z\text{ and all }x\text{ with }\beta_k(x,x)=0\ (k<s).
\tag{S5}
\]

\emph{Cuts and grouping.} Fix $C,\nu$ with (S4), and with (S5) if $p=2$ and $T$ is $p$-classical. For
$i<b$ let $\mu^i_{k,l}=\nu_{il}$ if $i<l$ and $\mu^i_{k,l}=0$ otherwise, independent of $k$, and put
\[
D_i=C_i+L(\mu^i),\qquad \sigma_i=\beta_i\ (i<s),\quad \sigma_i=0\ (i\ge s).
\]
The correction $L(\mu^i)$ is symmetric, because $\mu^i$ does not depend on $k$ and $\mu^i_{k,l}\ne0$
only for $l<s$, where $\beta_l$ is symmetric; so $D_i$ is symmetric, and $D_i=0$ for $i\ge s$. Impose
the $3b$ linear forms
\[
x\mapsto\nu_{ii}(x),\qquad \delta_i(x)=\sigma_i(x,x)\ (p=2),\qquad \kappa_i(x)=D_i(x,x,x)\ (p=3),
\]
with $\delta_i=0$ for $p\ne2$ and $\kappa_i=0$ for $p\ne3$; they are linear, since the expansions of
$\sigma_i(x+y,x+y)$ and $D_i(x+y,x+y,x+y)$ for these symmetric forms have mixed terms with
coefficients $2$, respectively $3$, and $t^p=t$ in $\Fp p$. Let $U$ be their common kernel. By \cref{prop:matchings}(i), $L(\mu^i)$ and $L(\mu^j)$ contribute $\mu^i_{\cdot,j}+\mu^j_{\cdot,i}=\nu_{ij}$ to the matching
coefficient at $(i,j)$ for $i\ne j$, and nothing at $i=j$, where $\nu_{ii}$ vanishes on $U$. Hence for $h\in U^5$
\[
T(h)=\sum_{A,i}\beta_i(h_A)D_i(h_{A^c})=\sum_{A,i}\sigma_i(h_A)D_i(h_{A^c}).
\]
With a projection $\pi$ of $V$ onto $U$ and $\sigma'_i$, $D'_i$ the forms $\sigma_i$, $D_i$ with $\pi$
applied in each slot, the grouping
of the proof of \cref{lem:small}(b), applied to the labellings of $(A,A^c)$ by
$(\sigma'_i,D'_i)$, which are distinct and form a permutation-invariant set, writes $\sum_{A,i}\sigma'_i(h_A)D'_i(h_{A^c})$ on all of $V^5$ as a combination of
symmetrised products of these $2b$ forms, and on $U^5$ this sum is $T(h)$.

Let $T$ be $p$-classical. A form with fewer than $p$ slots is $p$-classical, which settles $\sigma'_i$
for $p>2$ and $D'_i$ for $p>3$. For $p=2$, $\sigma'_i(y,y)=\delta_i(\pi y)=0$. For $p=3$,
$D'_i(y,y,y)=\kappa_i(\pi y)=0$. For $p=2$ and two equal arguments of $D'_i$, symmetry moves them to
the first two slots, and with $x=\pi y_0$, $z=\pi y_2$ in $U$ we have $\beta_k(x,x)=\delta_k(x)=0$ for
$k<s$, so $C_i(x,x,z)=0$ by (S5), while
$L(\mu^i)(x,x,z)=\sum_l\bigl(2\beta_l(x,z)\mu^i_{0,l}(x)+\beta_l(x,x)\mu^i_{0,l}(z)\bigr)=0$, as $2=0$
and $\mu^i_{0,l}\ne0$ only for $l<s$. Thus
$D'_i(x,x,z)=0$. This gives $\HS T{3b+2b}$.
\end{proof}

\subsection{Theorem A and the cost of the splits}\label{sec:lifts-proofA}

\begin{proof}[Proof of \cref{thm:A}]
By \cref{lem:small} and the passage from fixed length to partition rank for nondecreasing bounds
(\cref{sec:defs-differences}), applied to $r\mapsto r$ and $r\mapsto4r$, the cases $e=2,3,4$
hold. By the same passage it remains to prove $\SbF5{r\mapsto20491r}$. Throughout, $p$ is prime and
spaces are finite-dimensional over $\Fp p$.

\emph{Step 1.} By \cref{prop:matchings}(ii), every basis of a flip-stable subspace of slope
$>1280$ of the bilinear forms on such a space has free coordinates.

\emph{Step 2.} Let $B$ be a flip-stable subspace of slope $>1280$ of the bilinear forms on $W$, let
$F_t\in B$ and pairs $J_t$ for $t<v$, trilinear $G_t$, and $T\colon W^5\to\Fp p$ symmetric multilinear
with $T(h)=\sum_tF_t(h_{J_t})G_t(h_{J_t^c})$. Then $\HS T{5\dim B}$: a basis of the symmetric forms
in $B$ with zero diagonal, extended to the symmetric forms in $B$ and then to $B$, is adapted at
some $(a,s)$ and has free coordinates by Step 1, and with $F_t=\sum_if_{t,i}\beta_i$ we have
$T=E(G')$, $G'_{A,i}=\sum_{t:J_t=A}f_{t,i}G_t$, so \cref{prop:cost} with $\Lambda=1280$ applies.

\emph{Step 3.} Let $T\colon W^5\to\Fp p$ be symmetric multilinear with
$T(h)=\sum_{t<v}F_t(h_{J_t})G_t(h_{J_t^c})$ for arbitrary bilinear $F_t$, pairs $J_t$ and trilinear $G_t$.
Then $\HS T{20490v}$. The span $B_0$ of the $F_t$ and $F_t^{\flip}$ is flip-stable of dimension
$b_0\le2v$. \Cref{prop:regularise}, with $L=1280$ and the extension $\Fp{p^3}$ of degree $3$, gives
$U\le W$ such that the restrictions of $B_0$ to $U$ form a flip-stable space $B_U$ of slope $>1280$
(\cref{prop:regularise}(b)), with $b=\dim B_U\le b_0$ and $\dim W\le\dim U+8\cdot1280(b_0-b)$. Step 2
on $U$ and restriction to a subspace (\cref{sec:defs-differences}) give $\HS T{10240(b_0-b)+5b}$,
and $10240(b_0-b)+5b\le20490v$ with monotonicity in $N$.

\emph{Step 4.} Let $T\colon V^5\to\Fp p$ be symmetric multilinear with $\PR r(T)$, and let $u$, $v$,
$\psi_t$, $F_t$, $J_t$, $G_t$ and $W_0$ be as in \cref{sec:pencils-five}, so $u+v=r$ and $T$ is on
$W_0$ the sum of the $v$ terms $F_t(h_{J_t})G_t(h_{J_t^c})$. Step 3 on $W_0$ and restriction to the
common kernel of the $u$ forms $\psi_t$ (\cref{sec:defs-differences}) give $\HS T{u+20490v}$, and
$u+20490v\le20491r$. This is $\SbF5{r\mapsto20491r}$.
\end{proof}

Step 4 counts the cuts of the two kinds of splits separately. Together with the proof of
\cref{lem:small}(b) at order four and the decomposition built in \cref{prop:cost}, it gives the
principal structural statement of this section.

\begin{corollary}\label{cor:splitcost}
Let $p$ be prime, $V$ a finite-dimensional $\Fp p$-vector space, $e\in\{4,5\}$, $T\colon V^e\to\Fp p$
symmetric multilinear and $(A_j,a_j,b_j)_{j<r}$ a split presentation of length $r$ of $T$.
\begin{enumerate}[label=(\alph*)]
\item If $e=4$, $u$ is the number of $j$ with $\card{A_j}\ne2$ and $v$ the number of $j$ with
$\card{A_j}=2$, then $\HS T{u+4v}$.
\item If $e=5$, $u$ is the number of $j$ with $\card{A_j}\in\{1,4\}$ and $v$ the number of $j$ with
$\card{A_j}\in\{2,3\}$, then there are $b_0,b_1\in\N$ with $b_1\le b_0\le2v$ and
$\HS T{u+10240(b_0-b_1)+5b_1}$.
\item In (b) there are moreover $m,b\in\N$ with $b\le2v$ and $m+2b\le u+20490v$,
$\ell\colon\nset m\to\dual V$, symmetric bilinear forms $S_i$ and symmetric trilinear forms $C_i$ on
$V$ for $i<b$, all $p$-classical if $T$ is, such that
\[
T(h)=\sum_{A}\sum_{i<b}S_i(h_A)\,C_i(h_{A^c})
\]
for every $h\in V^5$ with $\ell_t(h_j)=0$ for all $j$ and $t$, where $A$ runs over the ten pairs
$\{a<c\}\subseteq\nset5$, $S_i(h_A)=S_i(h_a,h_c)$ and $h_{A^c}$ lists the other three entries of $h$ in
increasing order of position.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The proof of \cref{lem:small}(b) gives $\HS T{k+2t}$ with $k+2t\le u+4v$; apply monotonicity in
$N$ (\cref{sec:defs-differences}).

(b) Here $u$ and $v$ are the counts of \cref{sec:pencils-five}, as $1\le\card{A_j}\le4$. Step 3 of
the proof of \cref{thm:A} on $W_0$, followed by restriction to the common kernel of the $u$ forms
$\psi_t$ as in Step 4, gives (b) with $b_1=b$.

(c) The proof of \cref{prop:cost} builds this form with the $b$ forms $\sigma'_i$, the $b$ forms
$D'_i$ and $3b$ linear forms. The passages to $U$ and to $W_0$ in Steps 3 and 4 compose these forms
with a projection onto the subspace (\cref{sec:defs-differences}), which keeps their orders,
symmetry and classicality and the identity, and add at most $8\cdot1280\,b_0$ and $u$ linear forms;
as $b=\dim B_U\le b_0\le2v$, $m+2b\le u+8\cdot1280\,b_0+5b\le u+20490v$.
\end{proof}

\section{Integration with shared inputs}\label{sec:sums}

This section works at an arbitrary order $D$ and uses the decomposition hypothesis only through
$\SbF Df$ for one nondecreasing $f$. For a finite set $L\subseteq\dual V$ we write
$\ker L=\{v\in V:\ell(v)=0\text{ for all }\ell\in L\}$, and for a finite set $\Lambda$, forms
$S_x\colon V^{k_x}\to\Fp p$ ($x\in\Lambda$) and $\mu\colon\Lambda\to\N$ we define $\symProd(S,\mu;h)$ as in
\cref{def:symprod}(b) with $\Lambda$ in place of $\nset M$.

Integrating a combination of symmetrised products produces one integer lift $R_x$ for each generator
$S_x$, and every product that uses $S_x$ uses the same $R_x$. For instance, if $p$ is prime and $S_0,S_1$
are symmetric $p$-classical bilinear forms on $\Fp p^n$ with the integer lifts $R_0,R_1$ of the proof of
\cref{prop:classical}, then at order four the maps
$\pdiv{\binom{R_0}2}1$ and $\pdiv{R_0R_1}1$ have fourth differences $\cir p(\symProd(S,(2,0);h))$ and
$\cir p(\symProd(S,(1,1);h))$; the two rows share the input $R_0$. So inputs, not rows, are counted.

\subsection{Binomial sums}\label{sec:sums-binomial}

\begin{definition}\label{def:terms}
Let $K$ be a field and $V$ a $K$-vector space.
\begin{enumerate}[label=(\alph*)]
\item A \emph{term} $t=(\mathcal P,f,c)$ is a finite set $\mathcal P$ of subsets of $\nset e$, maps
$f_B\colon V^e\to K$ for $B\subseteq\nset e$, and $c\in K$, with value $t(h)=c\prod_{B\in\mathcal P}f_B(h)$;
it is \emph{valid on} $J$ if $\mathcal P$ partitions $J$ and $f_B$ is multilinear on $B$ for $B\in\mathcal P$.
\item For $W\subseteq V$, $J\subseteq\nset e$, $u\colon V^e\to K$ and $N\in\N$, $\Dec WJuN$ (a
\emph{decomposition of size at most $N$ on $W$}) means that there are a finite set $I$ with
$\card I\le N$ and terms $t_a$, $a\in I$, valid on $J$ with at least two blocks each, such that
$u(h)=\sum_{a\in I}t_a(h)$ whenever all $h_i\in W$.
\end{enumerate}
\end{definition}

\paragraph{Split presentations and restriction.}
Let $K$ be a field, $V$ a $K$-vector space and $T\colon V^d\to K$. If $\PR r(T)$, then
$\Dec W{\nset d}Tr$ for every $W\subseteq V$, the $j$-th term having the blocks $A_j,A_j^c$.
Conversely, if $\Dec V{\nset d}TN$, then $\PR r(T)$ for some $r\le N$: split off one block $B$ of each
term; the coefficient times the other factors is multilinear on $\nset d\setminus B$, and a map
multilinear on $B$ is a multilinear map of $\res hB$ (extend by zero). The restriction statement is
the following. Let $e\in\N$, let $f\colon\N\to\N$ be nondecreasing with $\SbF ef$, let $p$ be prime,
$V$ a finite-dimensional $\Fp p$-vector space, $O\subseteq\{p\}$, $T\colon V^e\to\Fp p$ symmetric and
multilinear, $L\subseteq\dual V$ finite and $N\in\N$ with $\Dec{\ker L}{\nset e}TN$, and suppose that
for every $q\in O$, $T(h)=0$ whenever $h_i\in\ker L$ for all $i$ and $h_i=h_j$ for all $i,j$ in some
$A\subseteq\nset e$ with $\card A=q$. Then there are a finite set $L'\subseteq\dual V$ with
$L\subseteq L'$, a finite set $\Lambda$, $k_x\in\N$ and multilinear $S_x\colon V^{k_x}\to\Fp p$ for
$x\in\Lambda$, and $c\colon\N^\Lambda\to\Fp p$, such that $\card{L'}+\card\Lambda\le\card L+f(N)$;
$2\le k_x<e$, $S_x$ is symmetric, and $S_x$ is $q$-classical for every $q\in O$, for every $x$; and
$T(h)=\sum_{\mu\in\nset{e+1}^\Lambda}c(\mu)\symProd(S,\mu;h)$ whenever $h_i\in\ker L'$ for all $i$.
Indeed, the restriction of $T$ to $(\ker L)^e$ is symmetric, $q$-classical for $q\in O$, and has $\PR r$
for some $r\le N$ by the comparison above; $\SbF ef$ at length $r$ gives forms $\ell_t$, $t<m$, and
generators on $\ker L$ with $m+\card\Lambda\le f(N)$, and composing everything with a projection $\pi$ onto
$\ker L$ fixing it (\cref{sec:defs-differences}) gives $L'=L\cup\{\ell_t\circ\pi\}$ and the $S_x$.

\begin{definition}\label{def:validsum}
Let $p\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For a set $V$, $R\colon V\to\Z$ and $e\in\N$, $\pdiv Re\colon V\to\T$ is $x\mapsto R(x)/p^e\bmod1$, read as $0$ if $p^e=0$.
If $V$ is an additive commutative group, $R$ has \emph{$p$-adic degree at most} $s\in\N$ if
$p^{j+1}$ divides $\cd thR(x)$ for all $j,t\in\N$ with $t>s+j(p\tm1)$, $h\in V^t$ and $x\in V$.
\item A \emph{binomial sum} $\Phi$ on a set $V$ consists of $k,q\in\N$, \emph{inputs} $R_i\colon V\to\Z$
and $s_i\in\N$ for $i\in\nset k$, and \emph{rows} given by $m_{ji}\in\N$, $e_j\in\N$, $z_j\in\Z$ for
$j\in\nset q$, $i\in\nset k$. Its value at $x\in V$ is
\[
\Phi(x)=\sum_{j<q}z_j\,\pdiv{\textstyle\prod_{i<k}\binom{R_i}{m_{ji}}}{e_j}(x),\qquad
\binom am=\frac{a(a-1)\cdots(a-m+1)}{m!}\quad(a\in\Z),
\]
and row $j$ has \emph{degree} $d_j=\sum_im_{ji}s_i+(e_j\tm1)(p\tm1)$.
\item For $V$ an additive commutative group, $\Phi$ is \emph{valid at} $D\in\N$ if every input $R_i$
has $p$-adic degree at most $s_i$ and satisfies $s_i\ge2$, and every row $j$ satisfies
$\sum_im_{ji}\ge2$, $e_j\ge1$ and $d_j\le D$.
\item For an additive homomorphism $L\colon V'\to V$, $\Phi\circ L$ has the inputs $R_i\circ L$ and
otherwise the data of $\Phi$; $\divp\Phi$ has $e_j+1$ in place of $e_j$; for a binomial sum $\Psi$ on
$V$, $\Phi\oplus\Psi$ has the inputs of $\Phi$ followed by those of $\Psi$, the rows of $\Phi$
followed by those of $\Psi$, and multiplicity $0$ for every row of one at every input of the other.
\end{enumerate}
\end{definition}

\paragraph{Closure properties.}
Let $p,D\in\N$ and let $\Phi,\Psi$ be binomial sums on a set $V$. Row by row, one has
$(\Phi\oplus\Psi)(x)=\Phi(x)+\Psi(x)$ for all $x$, and $p\,\divp\Phi(x)=\Phi(x)$ for all $x$ if $p$ is
prime. Let $V$ be an additive commutative group and $L\colon V'\to V$ an additive homomorphism of additive commutative groups. Then
$(\Phi\circ L)(x)=\Phi(L(x))$ for all $x$. If $\Phi$ and $\Psi$ are valid at $D$, then $\Phi$ is valid
at every $D'\ge D$; $\Phi\circ L$ and $\Phi\oplus\Psi$ are valid at $D$, as
$\cd th(R_i\circ L)(x)=\cd t{L\circ h}R_i(L(x))$; and $\divp\Phi$ is valid at $D+(p\tm1)$. If
$p\ge1$, $R\colon V\to\Z$ has $p$-adic degree at most $s$ and $e\ge1$, then
$\cd th\pdiv Re=\pdiv{\cd thR}e$ vanishes for $t>s+(e-1)(p-1)$, so $\deg\pdiv Re\le s+(e-1)(p-1)$.
For $p$ prime and maps $R_i\colon V\to\Z$ of $p$-adic degree at most $s_i$ and $m_i\in\N$, $i\in\nset k$,
with $s_i\ge1$, and $s_i\ge2$ or $m_i<p$, the product $\prod_i\binom{R_i}{m_i}$ has $p$-adic degree
at most $\sum_im_is_i$; this is Corollary~6.9 of Li \cite[p.~45]{LiSymmetricV5}, proved in Lean as
\texttt{B0055.hasPadicDegree\_prod\_choose} \cite{clarelab2026math}. Hence, if $p$ is prime and $\Phi$
is valid at $D$, every row $j$ has degree at most $d_j\le D$, and $\deg\Phi\le D$.

\begin{proposition}\label{prop:inputs}
Let $p$ be prime, $D\in\N$, $V$ an additive commutative group and $\Phi$ a binomial sum on $V$ with $k$
inputs, valid at $D$. There are $F_i\colon V\to\T$, $i\in\nset k$, with $\deg F_i\le D\tm1$ for every
$i$, such that $\Phi(x)=\Phi(x')$ whenever $F_i(x)=F_i(x')$ for every $i$.
\end{proposition}

\begin{proof}
Write $m_{ji}!=p^{f_{ji}}u_{ji}$ with $p\nmid u_{ji}$, let $b_i$ be the maximum of $e_j+f_{ji}$ over the rows
$j$ with $m_{ji}\ne0$, and put $F_i=\pdiv{R_i}{b_i}$ ($F_i=0$ if there is no such row). For such $j$ with
$b_i=e_j+f_{ji}$, the exponent of $p$ in $m!$ is less than $m/(p-1)$, so $(p-1)f_{ji}\le m_{ji}-1$; and
$s_i+m_{ji}-1<\sum_lm_{jl}s_l$, since $\sum_lm_{jl}\ge2$ and $s_l\ge2$. Hence
$s_i+(b_i-1)(p-1)<d_j\le D$, and $\deg F_i\le D-1$ by the closure properties after \cref{def:validsum}. If
$F_i(x)=F_i(x')$ for all $i$, then $p^{e_j+f_{ji}}\mid R_i(x)-R_i(x')$ whenever $m_{ji}\ne0$; as
$m!\binom am$ is an integer polynomial in $a$ and $p\nmid u_{ji}$, $p^{e_j}$ divides
$\binom{R_i(x)}{m_{ji}}-\binom{R_i(x')}{m_{ji}}$, so every row, and hence $\Phi$, takes the same value at
$x$ and $x'$.
\end{proof}

\subsection{The top difference of a binomial sum}\label{sec:sums-top}

In this subsection $p$ is prime. The top difference of a single row has the following form; this is
Proposition~7.3 of Li \cite[p.~48]{LiSymmetricV5}, proved in Lean as \texttt{B0055.cubeDiff\_binomial}
\cite{clarelab2026math}. Let $V$ be an
$\Fp p$-vector space, $R_i\colon V\to\Z$ of $p$-adic degree at most $s_i$ and $m_i\in\N$ for $i\in\nset k$,
with $s_i\ge1$, and $s_i\ge2$ or $m_i<p$, and let $e\ge1$ and $D=\sum_im_is_i+(e-1)(p-1)$. For
$B\subseteq\nset D$ and $i\in\nset k$ put $v_{B,i}=\fl{(\card B\tm s_i)/(p-1)}$ and
$\beta_i(B;h)=\bv\bigl(\topF{\pdiv{R_i}{v_{B,i}+1}},B;h\bigr)$, the top form being of order
$s_i+v_{B,i}(p-1)$. Then
\[
\cd Dh\pdiv{\textstyle\prod_i\binom{R_i}{m_i}}{e}(x)=\cir p\Bigl(\sum_{(\mathcal P,l)}
\prod_{B\in\mathcal P}\beta_{l(B)}(B;h)\Bigr),
\]
where $(\mathcal P,l)$ runs over the partitions $\mathcal P$ of $\nset D$ and the maps
$l\colon\mathcal P\to\nset k$ with $\card{l^{-1}(i)}=m_i$ for every $i$. If $e=1$, a nonzero product
has $\card B=s_{l(B)}+v_{B,l(B)}(p-1)$ for every block, and the block sizes add up to $D=\sum_im_is_i$; so
every $v_{B,l(B)}=0$, and the right-hand side is $\cir p(\symProd(G,m;h))$ for the forms $G_i$, the top forms
of $\pdiv{R_i}1$ of order $s_i$.

\begin{proposition}\label{prop:topdiff}
Let $p$ be prime, $V$ an $\Fp p$-vector space, $D\ge1$ and $\Phi$ a binomial sum on $V$ with $k$
inputs, valid at $D$. There is a map $T\colon V^D\to\Fp p$ with $\cd Dh\Phi(x)=\cir p(T(h))$ for all
$h\in V^D$ and $x\in V$, and $\Dec V{\nset D}T{2^Dk}$.
\end{proposition}

\begin{proof}
Let $\tau_j(h)$ be the sum inside $\cir p$ in the formula above for row $j$ if $d_j=D$, and $\tau_j=0$ if
$d_j<D$, as then the row has degree less than $D$ (closure properties after \cref{def:validsum}). With
$T(h)=\sum_jz_j\tau_j(h)$, additivity gives $\cd Dh\Phi(x)=\cir p(T(h))$. Each $\beta_i(B;\cdot)$ is
multilinear on $B$, being the evaluation on $B$ of the top form of a map whose degree is at most its order
(closure properties after \cref{def:validsum}; \cref{sec:defs-differences}). A pair $(\mathcal P,l)$ of row $j$ has $\sum_im_{ji}\ge2$ blocks, so its
block $B\ni0$ satisfies $B\ne\nset D$. Grouping by $B$ and $i=l(B)$,
\[
T(h)=\sum_{(B,i)}\beta_i(B;h)\,G_{B,i}(h),\qquad
G_{B,i}(h)=\sum_{j:\,d_j=D}z_j\sum_{\substack{(\mathcal P,l):\,B\in\mathcal P,\\ l(B)=i}}\
\prod_{B'\in\mathcal P\setminus\{B\}}\beta_{l(B')}(B';h),
\]
where $G_{B,i}$ is multilinear on $\nset D\setminus B$, which the blocks $B'\ne B$ partition. Each of the
at most $2^Dk$ pairs $(B,i)$ with $0\in B\ne\nset D$ gives one term with blocks $B$ and $\nset D\setminus B$.
\end{proof}

\subsection{Classical integration and contraction}\label{sec:sums-integration}

\begin{proposition}\label{prop:classical}
Let $D\ge1$ and let $f\colon\N\to\N$ be nondecreasing with $\SbF Df$. Let $p$ be prime, $n\in\N$,
$X=\Fp p^n$, $P\colon X\to\T$ with $\deg P\le D$, $T\colon X^D\to\Fp p$ with
$\cd DhP(x)=\cir p(T(h))$ for all $h,x$, $L_0\subseteq\dual X$ finite and $N\in\N$ with
$\Dec{\ker L_0}{\nset D}TN$, and suppose that $T(h)=0$ whenever $h_i\in\ker L_0$ for all $i$ and
$h_i=h_j$ for all $i,j$ in some $A\subseteq\nset D$ with $\card A=p$. Then there are a finite set
$L\subseteq\dual X$ with $L_0\subseteq L$, a binomial sum $\Phi$ on $X$ with $k$ inputs, valid at $D$,
and $P_<\colon X\to\T$ with $\deg P_<\le D\tm1$, such that $\card L+k\le\card{L_0}+f(N)$ and
$P(x)=P_<(x)+\Phi(x)$ for every $x\in\ker L$.
\end{proposition}

\begin{proof}
As a top form (\cref{sec:defs-differences}), $T$ is symmetric and multilinear, so the
restriction statement after \cref{def:terms} with $O=\{p\}$ gives $L'\supseteq L_0$, $\Lambda$,
$p$-classical symmetric generators $S_x$ of orders $k_x$ and $c$, with
$\card{L'}+\card\Lambda\le\card{L_0}+f(N)$ and the identity on $\ker L'$. For each $x$
the integer lift of Li \cite[Proposition~7.8(f), p.~51]{LiSymmetricV5}, proved in Lean as
\texttt{B0055.exists\_integral} \cite{clarelab2026math}, gives $R_x\colon X\to\Z$ of $p$-adic degree
at most $k_x$ with $\cd{k_x}h\pdiv{R_x}1(y)=\cir p(S_x(h))$ for all $h,y$; so $\deg\pdiv{R_x}1\le k_x$
(closure properties after \cref{def:validsum}) and $S_x$ is the top form of $\pdiv{R_x}1$ of order $k_x$.

The shared inputs are these $R_x$, one for each generator. Let $\mathcal M$ be the set of
$\mu\in\nset{D+1}^\Lambda$ with $\sum_x\mu_xk_x=D$; for $\mu\notin\mathcal M$, $\symProd(S,\mu;h)=0$, as
the block sizes of a nonzero labelled partition add up to $\sum_x\mu_xk_x\ne D$, and for $\mu\in\mathcal M$,
$\sum_x\mu_x\ge2$, as $k_x\le D-1$. Let $\Phi$ have the inputs $R_x$ with $s_x=k_x\ge2$ and, for
$\mu\in\mathcal M$, the row $m_{\mu x}=\mu_x$, $e_\mu=1$, $z_\mu=\val(c(\mu))$; it is valid at $D$ with
$d_\mu=D$ and has $\card\Lambda$ inputs. By the case $e=1$ of the formula of \cref{sec:sums-top}, the
unweighted monomial of row $\mu$ has $D$-th difference $\cir p(\symProd(S,\mu;h))$. The contribution of the
row is $\cir p(c(\mu)\symProd(S,\mu;h))$. Hence, for $h\in(\ker L')^D$ and all $y$,
\[
\cd Dh(P-\Phi)(y)=\cir p\Bigl(T(h)-\sum_{\mu\in\nset{D+1}^\Lambda}c(\mu)\symProd(S,\mu;h)\Bigr)=0.
\]
For a projection $\pi$ of $X$ onto $\ker L'$ fixing it, $L=L'$ and $P_<=(P-\Phi)\circ\pi$ have the
required properties, as $\cd DhP_<(y)=\cd D{\pi\circ h}(P-\Phi)(\pi(y))=0$ and $\pi(x)=x$ on $\ker L'$.
\end{proof}

\begin{proposition}\label{prop:contraction}
Let $p$ be prime, $V$ an $\Fp p$-vector space, $r\in\N$, $T\colon V^{r+p}\to\Fp p$, $L'\subseteq\dual V$
finite, $\Lambda$ a finite set, $k_x\in\N$ and $S_x\colon V^{k_x}\to\Fp p$ for $x\in\Lambda$, and
$c\colon\N^\Lambda\to\Fp p$. Suppose that $2\le k_x<r+p$ and $S_x$ is multilinear and symmetric for
every $x$, and that $T(h)=\sum_{\mu\in\nset{r+p+1}^\Lambda}c(\mu)\symProd(S,\mu;h)$ whenever
$h_i\in\ker L'$ for all $i$. Let $\kappa\colon\nset{r+p}\to\nset{r+1}$ send $i<p$ to $0$ and $i\ge p$
to $i-p+1$, and $T'(h')=T(h'\circ\kappa)$. Then $\Dec{\ker L'}{\nset{r+1}}{T'}{2^{r+p}\card\Lambda}$.
\end{proposition}

\begin{proof}
Let $A=\nset p\subseteq\nset{r+p}$ and let $\rho$ be a cyclic permutation of $A$, extended by the
identity, so $\rho^p=1$. Fix $h'\in(\ker L')^{r+1}$ and put $h=h'\circ\kappa$, so $h\circ\rho=h$ and
$T'(h')$ is given by the identity. The permutation $\rho$ acts on the labelled partitions $(\mathcal P,l)$ of $\nset{r+p}$ by moving the
blocks. This preserves the label counts and, as $h\circ\rho=h$ and the $S_x$ are symmetric, the
product $\prod_{B}\bv(S_{l(B)},B;h)$. The orbits have $1$ or $p$ elements, and an orbit of $p$
elements contributes $p$ times one value, that is $0$. So $T'(h')=\sum_{(\mathcal P,l)\in Y}
c(\mu_l)\prod_B\bv(S_{l(B)},B;h)$, where $\mu_l$ is the vector of label counts and $Y$ is the set of
fixed pairs whose blocks labelled $x$ have $k_x$ elements.

For $(\mathcal P,l)\in Y$, some block $B_0$ contains $A$. Indeed, let $B\ni0$; if $\rho(B)=B$, then $B$ contains the orbit $A$ of $0$. Otherwise the translates
$\rho^m(B)$, $m<p$, are $p$ distinct, hence disjoint, blocks; a point of $B$ outside $A$ would lie in
all of them, so they lie in $A$, are singletons, and $\card B=1<2$, a contradiction. As
$\card{B_0}<r+p$, $B_0\ne\nset{r+p}$. Since $\kappa(i)=\kappa(j)$ forces $i=j$ or $i,j\in A$, the
images $\kappa(B)$, $B\in\mathcal P$, are pairwise disjoint, and those with $B\ne B_0$ partition the
nonempty set $\nset{r+1}\setminus\kappa(B_0)$.

For $B$ with $A\subseteq B$ or $A\cap B=\emptyset$, the map
$h'\mapsto\bv(S_x,B;h'\circ\kappa)$ is multilinear on $\kappa(B)$. This is clear if $\kappa$ is
injective on $B$. If $A\subseteq B$, the variable $h'_0$ fills the $p$ slots of $A$. Expanding
$a+b$ in these slots gives a sum over the subsets of $A$ carrying $a$; $\rho$ permutes these subsets,
the summand is constant on orbits by symmetry, and only the orbits $\{\emptyset\}$ and $\{A\}$ have
fewer than $p$ elements, so the value is additive in $h'_0$. Scaling $h'_0$ by $\lambda$ multiplies it
by $\lambda^p=\lambda$.

Splitting off $B_0$ as in the proof of \cref{prop:topdiff}, $T'(h')=\sum_{(B,x)}\bv(S_x,B;h'\circ\kappa)\,G_{B,x}(h')$
for $h'\in(\ker L')^{r+1}$, where $(B,x)$ runs over the pairs with $A\subseteq B\ne\nset{r+p}$ and
$x\in\Lambda$, and $G_{B,x}(h')$ is the sum, over the pairs of $Y$ with $B\in\mathcal P$ and $l(B)=x$,
of $c(\mu_l)$ times the factors $\bv(S_{l(B')},B';h'\circ\kappa)$ of the other blocks, multilinear on
$\nset{r+1}\setminus\kappa(B)$ as their images partition this set and each, as $B'\cap A=\emptyset$, is multilinear on its image. This gives at most $2^{r+p}\card\Lambda$
terms with blocks $\kappa(B)\ni0$ and $\nset{r+1}\setminus\kappa(B)$.
\end{proof}

\section{Two linear bounds and recovery on the whole space}\label{sec:transfer}

This section deduces \cref{thm:B,thm:C} from bounds of the form $\SbF ef$. The integration of
\cref{sec:sums} uses two resources: a finite set $L$ of linear forms (the \emph{cuts}), the
polynomial being described only on $\ker L$, and recovering it on the whole space costs $D+1$ inputs
per cut (\cref{prop:telescoping}); and the inputs of a valid sum, paid once. \Cref{prop:twobudgets}
records the cost of one pass of the induction for each resource separately.

\subsection{Two budgets}\label{sec:transfer-budgets}

\begin{proposition}\label{prop:twobudgets}
Let $D\in\N$ and $A,B\colon\N\to\N$. Write $\SB DAB$\label{def:structure} for the statement: for
every prime $p$, every $n\in\N$, with $X=\Fp p^n$, all maps $P\colon X\to\T$ and $T\colon X^D\to\Fp p$
and every $N\in\N$ such that $\deg P\le D$, $\cd DhP(x)=\cir p(T(h))$ for all $h\in X^D$ and $x\in X$,
and $\Dec X{\nset D}TN$, there are a finite set $L\subseteq\dual X$, a sum $\Phi$ on $X$ valid at $D$
(\cref{def:validsum}) with $k$ inputs and $P_<\colon X\to\T$ with
\[
\card L\le A(N),\quad k\le B(N),\quad \deg P_<\le D\tm1,\quad P(x)=P_<(x)+\Phi(x)\ \text{ for all }x\in\ker L.
\]
\begin{enumerate}[label=(\roman*)]
\item If $\SB DAB$ and $A\le A'$, $B\le B'$ pointwise, then $\SB D{A'}{B'}$.
\item $\SB1{N\mapsto0}{N\mapsto0}$ holds.
\item Let $D\ge2$, let $f\colon\N\to\N$ be nondecreasing with $\SbF Df$, and let
$a_e,b_e\colon\N\to\N$ satisfy $\SB e{a_e}{b_e}$ for $1\le e<D$. Write $q=2^D$, $U=qf(N)$ and
$V_e=N+q\,b_e(U)$. If $f(N)\le A(N)$, $f(N)\le B(N)$ and
\[
f(N)+a_e(U)+f(V_e)\le A(N),\qquad b_e(U)+f(V_e)\le B(N)
\]
for all $N\in\N$ and $1\le e<D$, then $\SB DAB$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The same witnesses serve. (ii) A partition of $\nset1$ has at most one block, so a
decomposition of $T$ has no terms and $T=0$. Hence $\cd1hP=0$, $\deg P\le0$, and $L=\emptyset$, the
empty sum (no inputs and no rows; it is the zero map and valid at every order) and $P_<=P$ are
witnesses.

(iii) Fix $p,n,P,T,N$ as in the definition of $\SB DAB$. If $D<p$, no set of $p$ slots exists, so the
classicality hypothesis of \cref{prop:classical} holds on $X$ and that proposition with $L_0=\emptyset$
gives witnesses with $\card L+k\le f(N)$; both bounds follow from $f\le A$ and $f\le B$.

Let $D\ge p$, write $D=r+p$ and $e=r+1$, so $1\le e<D$, and let $\kappa\colon\nset D\to\nset e$ be the
map of \cref{prop:contraction}. As for every top form (\cref{sec:defs-differences}), $T$ is symmetric
and multilinear. The restriction statement after \cref{def:terms} with $L=\emptyset$ and $O=\emptyset$ gives cuts $L_1$ and $M$
generators expanding $T$ on $\ker L_1$ with $\card{L_1}+M\le f(N)$, and \cref{prop:contraction} gives
$\Dec{\ker L_1}{\nset e}{u}{2^DM}$ for $u(h)=T(h\circ\kappa)$. Choose a projection $\pi_1\colon X\to X$
onto $\ker L_1$ fixing $\ker L_1$ (\cref{sec:defs-differences}), and put
\[
P_1=p\,(P\circ\pi_1),\qquad T_1(h)=-T\bigl((\pi_1\circ h)\circ\kappa\bigr)\quad(h\in X^e).
\]
Write $\Delta_vg(y)=g(y+v)-g(y)$. Expanding $g(y+pv)=g(y)$ by $g(y+av)=\sum_{j\le a}\binom aj\Delta_v^jg(y)$
gives, by induction on the degree bound, $p\,\Delta_vg=0$ if $\deg g\le p-1$ and $p\,\Delta_vg=-\Delta_v^pg$
if $\deg g\le p$. Applied to $(r+1)$-fold and to $r$-fold differences of $P$, this gives, for
$\deg P\le D=r+p$,
\[
\deg(pP)\le e,\qquad \cd e{(v,w)}(pP)(x)=-\cd D{(v,\dots,v,w)}P(x)\quad(v\in X,\ w\in X^r),
\]
with $v$ repeated $p$ times, stated by Tao and Ziegler as (4.1) in their setting \cite[p.~14]{TaoZieglerLow}. Differences commute with precomposition by linear maps and are
invariant under reordering the directions, and $(\pi_1\circ h)\circ\kappa$ is a reordering of
$(\pi_1h_0,\dots,\pi_1h_0,\pi_1h_1,\dots,\pi_1h_r)$. Hence $\deg P_1\le e$ and
$\cd ehP_1(x)=-\cir p\bigl(T((\pi_1\circ h)\circ\kappa)\bigr)=\cir p(T_1(h))$. Since $\pi_1$ maps $X$
into $\ker L_1$, composing the decomposition of $u$ with $\pi_1$ and changing the sign give
$\Dec X{\nset e}{T_1}{U}$, as $2^DM\le U$. The bound $\SB e{a_e}{b_e}$ at budget $U$ gives cuts $L_2$
with $\card{L_2}\le a_e(U)$, a sum $\Phi_2$ valid at $e$ with $k_2\le b_e(U)$ inputs and $P_{<,2}$ of
degree at most $r$ with $P_1=P_{<,2}+\Phi_2$ on $\ker L_2$.

By the closure properties after \cref{def:validsum}, $\Psi=\divp{\Phi_2}$ is valid at $e+p-1=D$, so $\deg\Psi\le D$, and
$p\Psi=\Phi_2$. By \cref{prop:topdiff} there is $T_\Psi$ with $\cd Dh\Psi=\cir p(T_\Psi(h))$ and
$\Dec X{\nset D}{T_\Psi}{2^Dk_2}$. Put $P_2=P-\Psi$ and $T_2=T-T_\Psi$. Then $\deg P_2\le D$,
$\cd DhP_2(x)=\cir p(T_2(h))$, and adding the two decompositions gives $\Dec X{\nset D}{T_2}{V_e}$.

Let $W=\ker(L_1\cup L_2)$. For $y\in W$ one has $\pi_1y=y$, hence $pP_2(y)=P_1(y)-\Phi_2(y)=P_{<,2}(y)$.
We show that $T_2$ is $p$-classical on $W$. Let $h\in W^D$ be constant on $A\subseteq\nset D$ with
$\card A=p$. Choose $\sigma\in\Perm D$ with $\sigma(\nset p)=A$. As $\kappa$ is surjective, constant on
$\nset p$ and injective off $\nset p$, there is $h''\in W^e$ with $h\circ\sigma=h''\circ\kappa$. All
sums of entries of $h''$ lie in $W$, so the displayed identity for $P_2$ gives
\[
\cir p\bigl(T_2(h''\circ\kappa)\bigr)=\cd D{h''\circ\kappa}P_2(0)=-\cd e{h''}(pP_2)(0)
=-\cd e{h''}P_{<,2}(0)=0,
\]
as $\deg P_{<,2}\le e-1$. Since $T_2$ is symmetric (\cref{sec:defs-differences}) and $\cir p(a)=0$ only
for $a=0$, $T_2(h)=T_2(h\circ\sigma)=0$.

Now \cref{prop:classical} applies to $P_2$, $T_2$, $L_0=L_1\cup L_2$ and the restriction of the
decomposition to $W$, and gives $L_3\supseteq L_1\cup L_2$, $\Phi_3$ valid at $D$ with $k_3$ inputs
and $P_{<,3}$ of degree at most $D-1$ with $\card{L_3}+k_3\le\card{L_1\cup L_2}+f(V_e)$ and
$P_2=P_{<,3}+\Phi_3$ on $\ker L_3$. The witnesses are $L_3$, $\Psi\oplus\Phi_3$ and $P_{<,3}$ (closure
properties after \cref{def:validsum}): $\card{L_3}\le f(N)+a_e(U)+f(V_e)\le A(N)$, and, as
$\card{L_3}\ge\card{L_1\cup L_2}$, $k_2+k_3\le b_e(U)+f(V_e)\le B(N)$.
\end{proof}

With linear decomposition bounds the recurrence closes with linear budgets.

\begin{lemma}\label{lem:linearbudgets}
Let $d,c\in\N$ and suppose $\SbF e{r\mapsto c(r+1)}$ for every $e$ with $2\le e\le d+1$. Then for every
$D$ with $1\le D\le d+1$ there are $\alpha,\beta\in\N$ with
$\SB D{N\mapsto\alpha(N+1)}{N\mapsto\beta(N+1)}$.
\end{lemma}

\begin{proof}
Strong induction on $D$: for $D=1$ take $\alpha=\beta=0$ (\cref{prop:twobudgets}(ii)), and for $D\ge2$
apply \cref{prop:twobudgets}(iii) with $f(r)=c(r+1)$, $a_e(N)=\alpha_e(N+1)$ and $b_e(N)=\beta_e(N+1)$,
$\alpha_e,\beta_e$ given by the induction hypothesis for $1\le e<D$; since $U=2^Dc(N+1)$ and
$V_e=N+2^D\beta_e(U+1)$ are at most constants times $N+1$, each left-hand side of its conditions is at
most a constant, depending on $c$, $D$ and the $\alpha_e,\beta_e$, times $N+1$, and $\alpha$ and
$\beta$ are the sums of these constants.
\end{proof}

\subsection{Recovery on the whole space}\label{sec:transfer-telescoping}

The cuts are removed one at a time; $\Delta_u$ is the forward difference of the proof of
\cref{prop:twobudgets}.

\begin{proposition}\label{prop:telescoping}
Let $p$ be prime, $n,E\in\N$ with $E\ge2$, $X=\Fp p^n$, $P\colon X\to\T$ with $\deg P\le E$, $L\subseteq\dual X$
finite, $\Phi$ a sum on $X$ valid at $E$ with $k$ inputs, and $P_<\colon X\to\T$ with
$\deg P_<\le E-1$ and $P(x)=P_<(x)+\Phi(x)$ for all $x\in\ker L$. Then there are $m\in\N$, maps
$Q_i\colon X\to\T$ with $\deg Q_i\le E-1$ for $i\in\nset m$ and $F\colon\T^{\nset m}\to\T$ with
\[
m\le\card L\,(E+1)+1+k\qquad\text{and}\qquad P(x)=F\bigl((Q_i(x))_i\bigr)\ \text{ for all }x\in X.
\]
\end{proposition}

\begin{proof}
Extending linearly a right inverse of $x\mapsto(\ell(x))_{\ell\in L}$ on its image, take a linear $\pi\colon X\to X$ with image in $\ker L$ fixing
$\ker L$ and vectors $u_\ell$ with $x=\pi x+\sum_{\ell\in L}\ell(x)u_\ell$. Enumerate
$L=\{\ell_0,\dots,\ell_{m'-1}\}$, write $u_t=u_{\ell_t}$ and $z_t(x)=\pi x+\sum_{s<t}\ell_s(x)u_s$, so that
$z_{t+1}(x)=z_t(x)+\val(\ell_t(x))\,u_t$ and $z_{m'}(x)=x$. The $m'(E+1)+1+k$ inputs are $\cir p(\ell_t(x))$,
$\Delta_{u_t}^bP(z_t(x))$ for $1\le b\le E$, $P_<(\pi x)$ and the inputs $G_i$ of \cref{prop:inputs} for
$\Phi\circ\pi$, valid at $E$ by the closure properties after \cref{def:validsum}; each has degree at most
$E-1$, as $E\ge2$, $\deg\Delta_{u_t}^bP\le E-b$ and composition with linear maps preserves degree bounds. If all inputs agree at $x$
and $x'$, then $\ell_t(x)=\ell_t(x')$ for all $t$ and $P(\pi x)=P_<(\pi x)+\Phi(\pi x)=P(\pi x')$ by
\cref{prop:inputs}; by induction on $t$, $P(z_{t+1}(x))=\sum_{b\le a}\binom ab\Delta_{u_t}^bP(z_t(x))$ with
$a=\val(\ell_t(x))$ agrees at $x$ and $x'$, the term $b=0$ by induction, the terms $1\le b\le E$ being
inputs and the terms $b>E$ vanishing as $\deg P\le E$. So $P(x)=P(x')$; put $F(w)=P(x)$ for any $x$ with
inputs $w$, and $F(w)=0$ if there is none.
\end{proof}

\subsection{Proofs of Theorems B and C}\label{sec:transfer-proofs}

Both proofs rest on one calculation. Let $d,c'\in\N$ with $\SbF e{r\mapsto c'(r+1)}$ for
$2\le e\le d+1$, take $\alpha,\beta$ from \cref{lem:linearbudgets} at $D=d+1$, and put $C=0$ if $d=0$
and $C=2((d+2)\alpha+\beta)$ otherwise. Let $p,n,R,P,T$ satisfy the hypotheses of $\RbF d{\cdot}$, with
$X=\Fp p^n$. By the comparison of split presentations and decompositions after \cref{def:terms},
$\PR R(T)$ gives $\Dec X{\nset{d+1}}TR$. If $d=0$, no term splits $\nset1$, so $T=0$ and
$P(x)-P(0)=\cd1xP(0)=0$; take $m=0$ and $F$ constant with value $P(0)$. If $d\ge1$ and $R=0$, then $T$
is an empty sum, so $\deg P\le d$; take $m=1$, $Q_0=P$ and $F(w)=w_0$. If $d\ge1$ and $R\ge1$,
$\SB{d+1}{N\mapsto\alpha(N+1)}{N\mapsto\beta(N+1)}$ at $N=R$ gives $L,\Phi,P_<$ with
$\card L\le\alpha(R+1)$ and $k\le\beta(R+1)$, and \cref{prop:telescoping} with $E=d+1\ge2$ gives
$m\le(d+2)\card L+1+k\le((d+2)\alpha+\beta)(R+1)+1\le CR+1$, since $R+1\le2R$. Thus
$\RbF d{R\mapsto CR+1}$, with $C$ depending only on $d$ and $c'$.

\begin{proof}[Proof of \cref{thm:B}]
By \cref{lem:small} and the proof of \cref{thm:A} in \cref{sec:lifts-proofA}, $\SbF e{r\mapsto20491r}$
holds for $2\le e\le5$, the coefficients $1$ and $4$ of \cref{lem:small} being raised by enlarging the bound
(\cref{sec:defs-differences}). As $20491r\le20491(r+1)$, the calculation applies with $c'=20491$ for
each $d\le4$; let $C_d$ be its constant and $C=C_0+C_1+C_2+C_3+C_4$. Then $C_dR+1\le CR+1$, so
enlarging the bound (\cref{sec:defs-differences}) gives $\RbF d{R\mapsto CR+1}$ for every $d\le4$, and
the passage from fixed length for nondecreasing bounds (\cref{sec:defs-differences}) gives
$\Rb d{R\mapsto CR+1}$. The constant $C$ is chosen before $d$.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}]
First let $j,c\in\N$ with $\Sb e{r\mapsto c(r+1)}$ for $6\le e\le j+1$, and put $c'=\max(c,20491)$.
For $2\le e\le j+1$ with $e<6$, the bound $\SbF e{r\mapsto20491r}$ of the previous proof enlarges to
$\SbF e{r\mapsto c'(r+1)}$; for $6\le e\le j+1$, the passage to fixed length
(\cref{sec:defs-differences}) gives $\SbF e{r\mapsto c(r+1)}$, which enlarges to the same bound. The
calculation at $d=j$ gives $C_j$ with $\RbF j{R\mapsto C_jR+1}$, and the passage from fixed length for
nondecreasing bounds (\cref{sec:defs-differences}) gives $\Rb j{R\mapsto C_jR+1}$; at $j=d$ this is the
first assertion. For the second, let $\kappa\colon\N\to\N$ with $\Sb e{r\mapsto\kappa(e)(r+1)}$ for
$6\le e\le d+1$, and put $c=\sum_{i\le d+1}\kappa(i)$. The witnesses for $\kappa(e)(r+1)$ also witness
$\Sb e{r\mapsto c(r+1)}$ for $6\le e\le d+1$, hence for $6\le e\le j+1$ whenever $j\le d$. With
$C=\sum_{j\le d}C_j$ one has $C_jR+1\le CR+1$, so the witnesses of $\Rb j{R\mapsto C_jR+1}$ witness
$\Rb j{R\mapsto CR+1}$ for every $j\le d$.
\end{proof}

\begin{corollary}\label{cor:slope}
\begin{enumerate}[label=(\alph*)]
\item For $1\le d\le4$, $\Rb d{R\mapsto C_dR+1}$ holds with $C_d$ given by
\[
\begin{array}{c|cccc}
d&1&2&3&4\\\hline
C_d&3&4&364&12\,039\,116\,511\,247
\end{array}
\]
and $\Rb d{R\mapsto C_4R+1}$ holds for every $d\le4$.
\item $\Sb5{r\mapsto20480r}$ holds.
\item For every $e\in\N$ with $e\ge2$ and every $f\colon\N\to\N$ with $f(1)=0$, $\Sb ef$ fails.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The constants come from \cref{prop:twobudgets} with budgets proportional to $N$. For $1\le D\le3$,
$\SB D{N\mapsto N}{N\mapsto0}$: by the comparison after \cref{def:terms}, $\PR r(T)$ for some $r\le N$;
as $D\le3$, every term has a side with one slot, on which its factor is a linear form $\psi_j$, so $T$ vanishes on
$(\ker L)^D$ for $L=\{\psi_j\}$, and with $\pi$ as in \cref{prop:telescoping}, $L$, the empty sum and
$P_<=P\circ\pi$ are witnesses. From these, \cref{prop:twobudgets}(iii) with $f(r)=4r$
(\cref{lem:small}) and then with $f(r)=20491r$ (the bound at order five in the proof of \cref{thm:A})
gives budgets $\alpha N$, $\beta N$ at
orders four and five. If $d\ge1$ and $\SB{d+1}{N\mapsto\alpha N}{N\mapsto\beta N}$, then this bound at
$N=R$ and \cref{prop:telescoping} give $\RbF d{R\mapsto CR+1}$ for every $C\ge(d+2)\alpha+\beta$, also
for $R=0$; the values of $(d+2)\alpha+\beta$ are the $C_d$ of the table, the largest being $C_4$; for $d=0$ the calculation of \cref{sec:transfer-proofs} gives
$\RbF0{R\mapsto CR+1}$ for every $C$. The passage from fixed length for nondecreasing bounds
(\cref{sec:defs-differences}) concludes.

(b) Let $T\colon V^5\to\Fp p$ be symmetric multilinear with a split presentation of length $r$, and $u$, $v$
as in \cref{cor:splitcost}(b). \Cref{cor:splitcost}(b) gives
$b_1\le b_0\le2v$ with $\HS T{u+10240(b_0-b_1)+5b_1}$, and
$u+10240(b_0-b_1)+5b_1\le u+20480v\le20480r$ as $u+v=r$. Monotonicity in $N$ gives
$\SbF5{r\mapsto20480r}$, and the passage from fixed length for nondecreasing bounds concludes.

(c) Let $p=2$, $V=\Fp2$ and $T(h)=h_0h_1\cdots h_{e-1}$. Then $T$ is symmetric, $\PR1(T)$ holds with
the split $\{0\}$, $\{1,\dots,e-1\}$, and $T(1,\dots,1)=1$. If $\Sb ef$ held with $f(1)=0$, then $m=M=0$,
the sum in (iv) of \cref{def:bounds}(a) has the single term of the empty family $\mu$, and
$\symProd(S,\mu;h)=0$, since no partition of $\nset e$ has a labelling by $\nset0$; so $T=0$, a
contradiction.
\end{proof}

\appendix
\crefalias{section}{appendix}

\section{Free coordinates from first relations}\label{app:quartic}

This appendix proves the statement behind \cref{prop:matchings}(ii). The field $F$, the space $W$, the forms $\beta_i$,
pairs, matchings, $E$, $L$, $H=\im L$ and $J$ are as in \cref{sec:relations-expansions}; rank and
slope are as defined before \cref{prop:regularise}.

\needspace{12\baselineskip}
\begin{proposition}\label{prop:quartic}
Let $W$ be finite-dimensional, $B$ a space of bilinear forms on $W$ of slope $>4$ and
$\beta_0,\dots,\beta_{b-1}\in B$ linearly independent, and suppose that every family $G$ of trilinear
forms with $E(G)=0$ has all $G_{A,i}\in H$. Then for every family $G=(G_{A,i})$ of trilinear forms on
$W$ and every family $y=(y_{x,i,j})$ in $\dual W$:
\begin{enumerate}[label=(\alph*)]
\item if $E(G)=J(y)$, then $G_{A,i}\in H$ for all $A$ and $i$;
\item if $J(y)=0$, then $y=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textit{(a)} With $x(A,k)$ as before \cref{prop:matchings}, put $\lambda_{A,i,k,j}=y_{x(A,k),i,j}$ if $A$
is the first pair of $x(A,k)$, and $0$ otherwise. For $x=(A,A';t)$ the formula of
\cref{prop:matchings}(i) gives $y_{x,i,j}+0$, as $A'$ is not the first pair of $x=x(A',k')$. By
\cref{prop:matchings}(i) and linearity of $E$, $E\bigl((G_{A,i}-L(\lambda_{A,i}))_{A,i}\bigr)=0$, so
$G_{A,i}-L(\lambda_{A,i})\in H$ by hypothesis, and $G_{A,i}\in H$.

\textit{Family rank.} For a family $a=(a_i)_{i<b}$ in $\dual W$ let $r(a)$ be the dimension of the image
of $w\mapsto(a_i(w))_i$ in $F^b$; it is also the dimension of the span of the $a_i$, and $r(a)=0$ only
for $a=0$. (R1) If $P(u,w)=\sum_i\alpha_i(u)a_i(w)+\sum_j\alpha'_j(w)a'_j(u)$ for all $u,w$, with
arbitrary maps $\alpha_i,\alpha'_j\colon W\to F$, then $\rk P\le r(a)+r(a')$: on the common kernel of
the $a'_j$, of codimension $r(a')$, every $P(u,\cdot)$ lies in the span of the $a_i$. (R2) If $B$ has
slope $>M$ and the $\beta_i\in B$ are independent, then $r(a)=0$ or $M\,r(a)<\rk\sum_ia_i(z)\beta_i$
for some $z$, since these forms make up a subspace of $B$ of dimension $r(a)$.

\textit{Test (1), at slope $>2$.} If
$\sum_i\bigl(\beta_i(v_0,v_1)\ell_{3,i}(v_2)+\beta_i(v_0,v_2)\ell_{2,i}(v_1)+\beta_i(v_1,v_2)\ell_{1,i}(v_0)\bigr)=0$
for all $v\in W^3$, then $\ell_1=\ell_2=\ell_3=0$. Write $r_k=r(\ell_k)$. Fixing $v_2$, the form
$\sum_i\ell_{3,i}(v_2)\beta_i(v_0,v_1)$ equals minus the other two terms and has rank at most $r_1+r_2$
by (R1), and $r_3=0$ or $2r_3<r_1+r_2$ by (R2); fixing $v_1$ or $v_0$ gives the same bound for $r_2$
and $r_1$. A largest positive $r_k$ would be smaller than the mean of the other two, so all $r_k$
vanish. As $L(\lambda)(v)$ is the left side with $\ell_3=\lambda_2$, $\ell_2=\lambda_1$,
$\ell_1=\lambda_0$, the map $L$ is injective at slope $>M$ for any $M\ge2$; in particular, if
$m_0+m_1+m_2=0$ where $m_k=L(\lambda)$ with $\lambda_{k_1}=0$ for $k_1\ne k$, then all $m_k=0$.

\textit{Test (2), at slope $>3$.} If $\mu,\nu$ are families in $\dual W$ and for every $z\in W$ the form
$E_z(u,w)=\sum_l\beta_l(u,z)\mu_l(w)+\sum_l\nu_l(u)\beta_l(w,z)$ lies in $B$, then $\mu=\nu=0$. Let
$a=r(\mu)$, $a'=r(\nu)$ and $t=\dim\{E_z:z\in W\}$. By (R1) every $E_z$ has rank at most $a+a'$, so
$t=0$ or $3t<a+a'$ by slope. If $a>0$, (R2) gives $w$ with $3a<\rk\sum_i\mu_i(w)\beta_i$, the rank
of $z\mapsto\sum_i\mu_i(w)\beta_i(\cdot,z)$; this map differs from $z\mapsto E_z(\cdot,w)$, of image
dimension at most $t$, by a map into the span of the $\nu_l$, so $3a<t+a'$. Fixing $u$ instead gives
$3a'<t+a$ if $a'>0$. The largest of $a,a',t$, if positive, would be less than two thirds of itself, so $a=a'=0$.

\textit{Test (3), at slope $>4$.} Let $c$ be a bilinear form, $\ell\in\dual W$ and $z_0\in W$ with
$\ell(z_0)=1$, and let $m=(m_0,m_1,m_2)$ be families in $\dual W$ with $c(v_0,v_1)\ell(v_2)=L(m)(v)$
for all $v\in W^3$. Then $c=\sum_im_{2,i}(z_0)\beta_i$. Put $a=r(m_0)$, $a'=r(m_1)$, normalise the
singleton by $m'_i=m_{2,i}-m_{2,i}(z_0)\ell$, so that $m'_i(z)=m_{2,i}(z-\ell(z)z_0)$, and put $t=r(m')$;
then $r(m_2)\le t+1$. Fixing $v_0$, the form $\sum_im_{0,i}(v_0)\beta_i(v_1,v_2)$ equals
$c(v_0,v_1)\ell(v_2)$ minus the terms of $m_1$ and $m_2$ and has rank at most $1+a'+t+1$ by (R1), and
$a=0$ or $4a<a'+t+2$; fixing $v_1$ gives $a'=0$ or $4a'<a+t+2$. Substituting $v_2=z-\ell(z)z_0$ kills
the left side of the hypothesis and writes $\sum_im'_i(z)\beta_i(v_0,v_1)$ through the terms of $m_0$
and $m_1$, so $t=0$ or $4t<a+a'$. A positive largest of $a,a',t$ would be less than half of itself plus
one half; so $m_0=m_1=0$, and $v_2=z_0$ gives $c=\sum_im_{2,i}(z_0)\beta_i$.

For $Q\in\binom{\nset4}2$ write $\nset4\setminus Q=\{s<s'\}$, so $\nset5\setminus Q=\{s,s',4\}$.

\textit{A quartic reduction.} Let $c_{Q,i}$ be bilinear forms on $W$, for $Q\in\binom{\nset4}2$ and
$i<b$, with $\sum_{Q\in\binom{\nset4}2}\sum_i\beta_i(h_Q)\,c_{Q,i}(h_s,h_{s'})=0$ for all $h\in W^5$.
Then every $c_{Q,i}$ lies in $B$. For $W\ne0$ (else $c_{Q,i}=0$) choose $z_0\in W$ and $\ell\in\dual W$
with $\ell(z_0)=1$, and let $G_{Q,i}(v)=c_{Q,i}(v_0,v_1)\ell(v_2)$ for
$Q\in\binom{\nset4}2$ and $G_{A,i}=0$ for pairs $A\ni4$. Then $E(G)(h)$ is $\ell(h_4)$ times the given
sum, so $E(G)=0$, by hypothesis $G_{Q,i}=L(m)$ for some $m$, and test (3) puts $c_{Q,i}$ in $B$.

\textit{(b)} Let $J(y)=0$, fix $z\in W$ and evaluate at $h$ with $h_4=z$. For $Q\in\binom{\nset4}2$
let $x_1$ be the matching with pairs $Q$ and $\{s,4\}$ and slot $s'$, $x_2$ the one with pairs $Q$ and
$\{s',4\}$ and slot $s$, and put $\mu_{i,l}=y_{x_1,i,l}$ if $Q$ is the first pair of $x_1$ and
$\mu_{i,l}=y_{x_1,l,i}$ otherwise, and $\nu_{i,l}$ in the same way from $x_2$. Let
\[
\varphi_{Q,i}(u,w)=
\begin{cases}
\sum_ly_{(Q,\nset4\setminus Q;4),i,l}(z)\,\beta_l(u,w),&0\in Q,\\
0,&0\notin Q,
\end{cases}
\;+\sum_l\beta_l(u,z)\,\mu_{i,l}(w)+\sum_l\nu_{i,l}(u)\,\beta_l(w,z).
\]
The first summand is defined because $(Q,\nset4\setminus Q;4)$ is a matching exactly when $0\in Q$.
Every matching occurs once here, the three with slot $4$ through their first pair and the twelve
others as $x_1$ or $x_2$ of their pair avoiding $4$, so
$J(y)(h)=\sum_{Q\in\binom{\nset4}2}\sum_i\beta_i(h_Q)\,\varphi_{Q,i}(h_s,h_{s'})=0$, and the quartic
reduction puts every $\varphi_{Q,i}$ in $B$. Its first summand lies in $B$, so the form $E_z$ of
test (2) for $\mu_{i,\cdot},\nu_{i,\cdot}$ lies in $B$ for every $z$, and $\mu_{i,\cdot}=\nu_{i,\cdot}=0$.
This kills the twelve
matchings meeting slot $4$ in a pair. Let $\xi_0,\xi_1,\xi_2$ be the matchings $(01,23;4)$,
$(02,13;4)$, $(03,12;4)$, fix also $h_3=w$ and put
$\ell_{3,k}=\sum_ly_{\xi_0,k,l}(z)\beta_l(\cdot,w)$, $\ell_{2,k}=\sum_ly_{\xi_1,k,l}(z)\beta_l(\cdot,w)$
and $\ell_{1,l}=\sum_ky_{\xi_2,k,l}(z)\beta_k(\cdot,w)$. Then $J(y)(v_0,v_1,v_2,w,z)$ is the left side
of test (1) at $v$, so the three families vanish for every $w$, and independence of the $\beta_l$
gives $y_{\xi_j,k,l}(z)=0$ for all $j,k,l$ and every $z$.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:A,thm:B,thm:C} they are declarations of batch \texttt{B0169} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and their restatements in the Lake
project \texttt{papers/P0055/lean} of \cite{li2026math}, where also the second and third assertions of
\cref{thm:B} and the second assertion of \cref{thm:C} are proved; for
\cref{prop:regularise,lem:regular,prop:firstrel,prop:matchings,cor:splitcost,cor:slope,prop:quartic}
they are declarations of that Lake project together with the declarations of batch \texttt{B0169}
from which they are proved; for all other numbered statements they are declarations of batch
\texttt{B0169}. The unnumbered statement on degree $D<p$ in \cref{sec:intro} is \path{cor_diagonal} in
\path{P0055/Diagonal.lean}. Where a row names a file of Mathlib, a path such as
\path{Mathlib/LinearAlgebra/Dual/Defs.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{papers/P0055/lean/lake-manifest.json}, and the names in it are
full names.

A path such as \texttt{B0169/Statements/Main.lean} denotes the file
\path{batches/B0169/B0169/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\rev}}, the commit of the tag
\texttt{B0169}, and the names in it are relative to the namespace \texttt{B0169}. Batch
\texttt{B0169} contains, in its directories \texttt{batches/B0169/B0055} and
\texttt{batches/B0169/B0066}, unchanged copies of those files of batches \texttt{B0055} and
\texttt{B0066} of \cite{clarelab2026math} that its own files import directly or indirectly, and no
source of other authors. A path such as \texttt{B0055/Statements/Main.lean} denotes the file
\path{batches/B0169/B0055/Statements/Main.lean}, and a path such as \texttt{B0066/Diagonal.lean}
denotes the file \path{batches/B0169/B0066/Diagonal.lean}, both at the same commit; the names in them
are relative to the namespaces \texttt{B0055} and \texttt{B0066}, respectively. A path such as
\texttt{P0055/Theorems.lean} denotes the file \path{papers/P0055/lean/P0055/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0055}.

\input{leanmap}

\end{document}